\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=23.5cm,headheight=15pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{fancyhdr,xcolor,needspace}
\definecolor{ink}{RGB}{17,67,122}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,linktoc=all,
hyperfootnotes=false,pdfauthor={Ziming Wang},
pdftitle={Discrete restriction below six and spectral windows on quaternary ellipsoids}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\diag}{diag}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]\emergencystretch=1em
\title{\bfseries Discrete restriction below six and spectral windows\\on quaternary ellipsoids}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-1.25cm}
\thispagestyle{plain}
\begingroup
\renewcommand*\thefootnote{}
\endgroup
\begin{abstract}
Let $Q(k)=k^{\mathsf T}Ak$ with $A$ a fixed positive definite symmetric integer
matrix of order four. For $R=\sqrt n$ we prove that the extension operator on
$Q(k)=n$ has $\ell^2$ to $L^{62/11}(\T^4)$ norm $O_{Q,\eps}(R^{9/31+\eps})$.
This extends the range $p\ge6$ of Bourgain and Demeter
\cite[Theorem~2.7]{Dec} for the sphere. For $p>62/11$, including six, the norm is comparable
to $R_*^{-4/p}$ times the square root of the number of lattice points, where $R_*$
is the radius after removing the common dilations forced at anisotropic primes.
We determine the norm on unions of levels and the extremal orders on consecutive levels.
In dimensions $D\ge5$ we remove the power loss for $p>2(D-1)/(D-3)$.
\end{abstract}
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}\label{intro}
\subsection{Background and motivation}
Let $D\ge4$ and let $Q(x)=x^{\mathsf T}Ax$ for a fixed positive definite symmetric matrix
$A$ with integer entries. Given an integer $n\ge1$, write $R=\sqrt n$ and
$\alpha=D/2-1$. We study the extension operator
$$
 E_{Q,n}a(x)=\sum_{k\in S_{Q,n}}a_k e(k\cdot x),\quad
 S_{Q,n}=\{k\in\Z^D:Q(k)=n\},\quad e(t)=\exp(2\pi it),
$$
on $\T^D=\R^D/\Z^D$ with probability Haar measure. The coefficients are arbitrary
complex numbers. We seek estimates uniform in $n$. A fixed rational matrix can also
be used for a single level by clearing denominators and rescaling $R$ by a fixed factor.

For $A=I$ the sums are eigenfunctions of the Laplacian on the square torus.
Bourgain's discrete restriction problem \cite{B}, in the formulation of
Bourgain and Demeter \cite[Conjecture~2.6]{Dec}, asks whether
$$
 \|E_{I,n}a\|_p\lesssim_{\eps,p} R^{\alpha-D/p+\eps}\|a\|_2
 \quad\text{for every }p\ge 2D/(D-2)\text{ and }\eps>0.
$$
Here $\lesssim$ denotes an upper bound up to a constant, and $\sim$ denotes comparison
in both directions. The exponent is forced on levels of size comparable to $R^{D-2}$
by taking equal coefficients and integrating on a ball of radius $c/R$. Combining
decoupling with their large value estimate \cite{BD}, Bourgain and Demeter proved the
bound for $p\ge2(D-1)/(D-3)$ in \cite[Theorem~2.7]{Dec}.

In four variables this leaves a gap between four and six. At four the problem for
indicator functions is to bound the number of additive quadruples in any subset of
a sphere. Bourgain and Demeter \cite{BDfour} obtained the required bound in terms
of the radius for the full sphere. For subsets of size $M$, Mudgal
\cite[Theorem~7.1]{Mudgal} obtained the bound $O_\eps(R^\eps M^{7/3-1/2766})$.
For arbitrary points on the real three-sphere, Wang \cite{real} obtained
$M^{7/3}$ up to logarithms. Such estimates in terms of $M$ are particularly effective
when the support is small. We exploit this distinction for the sixth moment,
combining an incidence bound with an estimate that improves as the support grows.
The bilinear estimate of J.~Wang \cite[Corollary~8.1]{JW} concerns two radii.
At equal radii in dimension four, taking both functions equal gives an $L^4$ norm bound
of order $R^{1/4+\eps}$ for normalized eigenfunctions.

A different approach in Wang \cite[Theorems~1.1 and 1.2]{Wang} gives the critical
fourth moment bound under the rational-point height inequality stated there as (1.2).
That result is uniform even for real ellipsoids in a fixed box. Our estimates below
use the arithmetic of a fixed integral form and require no height inequality.
We return to the consequence of the fourth moment bound in Section~\ref{conditional}.

A second question is when the factor $R^\eps$ can be removed. For the square torus
in dimension at least five, Pezzi \cite[Conjecture~1.1 and Theorems~1.2--1.3]{Pez}
formulated the lossless bound and proved it for $p>2D/(D-4)$. His logarithmic estimate holds for $p>6$ in dimension five
and $p>2D/(D-3)$ in dimensions at least six. For positive definite integral quadratic forms in $D\ge5$
variables, Cook, Hughes and Palsson \cite[Theorem~1]{CHP} give the sufficient
condition $p>2+192/(D-4)$, since the singular locus consists of the origin.
For related work on removing losses for discrete quadratic surfaces see
Henriot and Hughes \cite{HH}. In dimension four even the number of points on a
sphere can exceed a constant multiple of $R^2$. The arithmetic factor in our
estimates accounts for this variation.

For a window of radii $[R-\delta,R+\delta]$, bounds for the corresponding spectral
projection were studied by Germain and Rydin Myerson \cite{GRM}.
Pezzi \cite[Theorem~1.4]{Pez} obtained the expected bound on the square torus
for $D\ge5$, $p>2D/(D-4)$ and $R^{-1}\lesssim\delta\le1$.
The companion manuscript \cite{windows} treats windows on the square four-torus.
The width of a window ceases to describe the norm accurately when the window
contains only a few levels. Even the total number of points can be insufficient,
as the examples in Section~\ref{examples} show.

\subsection{Main results}
Let $\sigma_b(n)=\sum_{d\mid n}d^b$, $\Sigma_4(n)=\sigma_{-1}(n)$ and
$\Sigma_D(n)=1$ for $D\ge5$.

\begin{theorem}\label{below}
Let $D=4$ and $p_*=62/11$. For every $\eps>0$,
\begin{equation}\label{belowpower}
 \|E_{Q,n}a\|_{p_*}\lesssim_{\eps,Q}R^{1-4/p_*+\eps}\|a\|_2.
\end{equation}
For $p_*<p\le\infty$,
$$
 \|E_{Q,n}a\|_p\lesssim_{p,Q}R^{1-4/p}\sqrt{\sigma_{-1}(n)}\|a\|_2.
$$
\end{theorem}

For the sphere and odd $n$ the norm at six is comparable to
$R^{1/3}\sqrt{\sigma_{-1}(n)}$. This follows from Theorem~\ref{shellconstant}.
The factor $\sigma_{-1}(n)$ is unbounded on odd integers, for instance on products
of successive odd primes. We retain the small power loss at $p_*$.
The critical estimate at four for arbitrary coefficients remains outside the
unconditional range proved here.

\begin{theorem}\label{main}
If $2(D-1)/(D-3)<p\le\infty$, then
\begin{equation}\label{strong}
 \|E_{Q,n}a\|_p\lesssim_{p,Q}
 R^{\alpha-D/p}\sqrt{\Sigma_D(n)}\,\|a\|_2 .
\end{equation}
\end{theorem}

In dimension five this gives the bound without loss for every $p>4$.
Both the second part of Theorem~\ref{below} and Theorem~\ref{main} follow from
the next implication once the corresponding estimates with a small loss are proved.

\begin{theorem}\label{upgrade}
Suppose that for some $2D/(D-2)\le p_1<\infty$ and every $\eps>0$ one has
\begin{equation}\label{powerinput}
 \|E_{Q,n}a\|_{p_1}\lesssim_{\eps,p_1,Q}R^{\alpha-D/p_1+\eps}\|a\|_2
\end{equation}
uniformly in $n$. Then \eqref{strong} holds for each $p_1<p\le\infty$.
\end{theorem}

For a set $\mathcal I$ of positive integers let $P^Q_{\mathcal I}$ be orthogonal
projection onto the frequencies in $\bigcup_{n\in\mathcal I}S_{Q,n}$. In four
variables, write $r_Q(n)=|S_{Q,n}|$. For each represented $n$, let $b(n)$ be
the product of the common coordinate factors forced by local solutions at primes
where $Q$ has no nontrivial zero over the local field. The precise definition is
given in Section~\ref{densities}. For $p_*<p<\infty$ and any nonempty collection
of represented levels in $[R^2/4,4R^2]$, Theorem~\ref{exactQ} gives
$$
 \|P^Q_{\mathcal I}\|_{2\to p}\sim_{Q,p}
 \max_b (R/b)^{-4/p}
 \left(\sum_{n\in\mathcal I:\,b(n)=b}r_Q(n)\right)^{1/2}.
$$
At infinity the norm equals the square root of the total count. For the
representation problem with bounded divisibility at the anisotropic primes see
Hanke \cite[Theorem~6.3]{Hanke}. We derive the counting estimates we need from the
same kernel decomposition used for the operator bound.

There are two different scales for the extremal norms on consecutive levels.
For example, suppose $\det A$ is nonsquare and $p_*<p<\infty$. For integers
$X\le N\le2X$ and $H_0(Q)\le H\le X$, let $\mathcal I(N,H)=\{N+1,\ldots,N+H\}$.
For $X$ sufficiently large we obtain
$$
\begin{aligned}
 \max_N \|P^Q_{\mathcal I(N,H)}\|_{2\to p}^2
 &\sim X^{1-4/p}\left(H+\sqrt{\log\log X}\right),\\
 \min_N \|P^Q_{\mathcal I(N,H)}\|_{2\to p}^2
 &\sim X^{1-4/p}H(\log\log X)^{-1/(2k(H))}.
\end{aligned}
$$
Here $k(H)=\rho H+O_Q(1)$ counts the least number of admissible positions
remaining after local dilations are taken into account, with $\rho>0$.
The integer $k(H)$ itself is needed in the exponent for short intervals.
Theorem~\ref{twoends} treats all lengths, including the exceptional ones, and
both square and nonsquare determinants.

\subsection{Organization}
Section~\ref{kernel} gives the initial estimate on ellipsoids by the circle method
and decoupling. In Section~\ref{remove} we sort spatial fractions by their reduced
denominators and prove Theorem~\ref{upgrade}. In Section~\ref{counts} a fourth
moment bound for each block leads to a mixed sixth moment estimate and the proof
of Theorem~\ref{below}. Section~\ref{shell} gives the projection estimates, first
for spheres and then for fixed quaternary forms. In Section~\ref{extremal} we use
the local factors to estimate the largest and smallest positive norms over
consecutive levels.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item The implicit constants may depend on $D$, $A$, fixed exponents and fixed
cutoffs. They are independent of the level, the coefficients and the spectral
window. An exponent $\eps>0$ may be decreased at each occurrence.
\item Dyadic parameters start at one. In specifying a dyadic block, $y\sim Y$
means $Y\le y<2Y$. Outside these decompositions $\sim$ has its comparison meaning.
\item We write $(u,v)$ and $[u,v]$ for the greatest common divisor and least
common multiple. For a prime $l$, $v_l$ denotes the valuation with $v_l(l)=1$
and $v_l(0)=\infty$. The notation $l^a\Vert n$ means $v_l(n)=a$.
\item We use $\|a\|_2$ for the counting-measure norm of the coefficient vector and
$\|F\|_p$ for the norm on the torus. We write $p'$ for the conjugate exponent.
\end{itemize}

\section{The kernel of a quadratic level}\label{kernel}
\subsection{Arc decomposition}
Write $e_q(t)=e(t/q)$. We use the Fourier convention
$\widehat F(k)=\int_{\T^D}F(x)e(-k\cdot x)\dd x$. Choose a smooth cutoff
$\varrho$ with compact support, equal to one near $Q=1$. We have
$$
K(x)=\sum_{Q(k)=n}e(k\cdot x)
=\int_\T e(-nt)\sum_{k\in\Z^D}
\varrho(k/R)e(t Q(k)+k\cdot x)\dd t.
$$
In all estimates uniform in $n$ it suffices to take $R$ sufficiently large,
since any bounded range contains only finitely many levels.
Cut the circle into arcs at the mediants of consecutive Farey
fractions of order $N=\lfloor R\rfloor$. On the arc at a reduced
fraction $a/q$, write $t=a/q+\tau$. The arc lies in
$|\tau|\le1/(qN)$ and contains the core $|\tau|\le1/(2qN)$.
Write
$$
S_q(a,h)=\sum_{z\bmod q}e_q(aQ(z)+h\cdot z),\quad
I_\tau(y)=\int_{\R^D}\varrho(\xi/R)e(\tau Q(\xi)+\xi\cdot y)\dd\xi.
$$
Unless specified otherwise, residue variables such as $z,h$ in
$Q$ and the dot products are vectors in $D$ coordinates.
Poisson summation in each residue class gives
\begin{equation}\label{poisson}
\sum_k\varrho(k/R)e(tQ(k)+k\cdot x)
=q^{-D}\sum_{h\in\Z^D} S_q(a,h) I_\tau(x-h/q).
\end{equation}
The residue sums come from finite Fourier inversion, and the periodized
integrals converge absolutely by the decay below. For $1+R^2|\tau|\sim T$ we have $T\lesssim R/q$ and
\begin{equation}\label{decay}
|I_\tau(y)|\lesssim_B R^D T^{-D/2}(1+R|y|/T)^{-B}
\quad(B>0).
\end{equation}
Indeed after rescaling, diagonalize the quadratic phase by a fixed
orthogonal change of variables. Insert a product cutoff equal to one
on the support of the amplitude and expand that amplitude by Fourier
inversion. The one-dimensional second derivative bound in each
variable gives $O(R^DT^{-D/2})$ uniformly in the linear part.
For $R|y|$ larger than a sufficiently large multiple of $T$ use
repeated integration by parts in the direction of $y$ instead.
In particular the absolute sum of these integrals over all shifts
$h/q$ is $O(R^DT^{-D/2})$ by spacing.

\subsection{Completion of the numerator}
For $(a,q)=1$,
\begin{equation}\label{gauss}
|S_q(a,h)|\lesssim q^{D/2}.
\end{equation}
Squaring and differencing gives an upper bound for the square by
$q^D$ times the number of $z\bmod q$ with $2Az=0\bmod q$.
This number is at most $|\det(2A)|$ by the Smith normal form.

Factor $q=q_1 q_2$ with $q_1$ the product of primes exactly
dividing $q$ and not dividing $2n\det A$. Thus $q_1$ is squarefree
and coprime to $q_2$. For fixed $\tau$ let $\chi_{q,\tau}(a)$ indicate
membership of $a/q+\tau$ in the arc at $a/q$. We use
\begin{equation}\label{kloosterman}
\left|\sum_{a\bmod q}^{*}\chi_{q,\tau}(a)
e_q(-na)S_q(a,h)\right|
\lesssim_\eps q^{(D+1)/2+\eps}\sqrt{q_2}.
\end{equation}
The star denotes units for a scalar numerator. The bound also
holds when the indicator is replaced by one.

To verify the effect of the endpoints, let $q>1$. The two neighboring denominators are the representatives
of $\pm\bar a$ in $(N-q,N]$, where $\bar a$ denotes inversion
modulo $q$. For a neighbor of denominator $b$ the distance to the
mediant is $1/(q(q+b))$. The indicator on units thus extends to a union of a
bounded number of intervals in $\bar a$ on the residue circle.
Its normalized Fourier coefficients have absolute sum
$O(\log(2q))$ by the geometric sum formula. It suffices to insert
$e_q(l\bar a)$ in the complete sum for an arbitrary integer $l$.

By the Chinese remainder theorem this sum factors, with invertible
local rescalings of the phases. On $q_2$ use \eqref{gauss} and sum
absolutely, at cost $O(q_2^{D/2+1})$. At each prime $b\mid q_1$ complete squares in the
vector variable and use the quadratic Gauss sum. Up to a scalar of
modulus $b^{D/2}$ the factor is
$$
\sum_{a\bmod b}^*\left(\frac{a}{b}\right)^D
e_b(ua+v\bar a),\quad u\ne0\bmod b .
$$
When $D$ is even the bound $2\sqrt b$ follows from the Weil
bound for Kloosterman sums \cite[Theorem~11.11]{IK}, with the
case $v=0$ immediate. For odd $D$, let $\psi$ be the quadratic
character modulo $b$ and $\tau_b=\sum_{x\bmod b}\psi(x)e_b(x)$.
The Sali\'e sum above equals
$$
\psi(u)\tau_b\sum_{z^2\equiv4uv\bmod b}e_b(z) .
$$
Indeed, take the unnormalized Fourier transform in $v$ with
phase $e_b(-tv)$. Both transforms vanish at $t=0$. For $t\ne0$
they equal $b\psi(t)e_b(u/t)$, by orthogonality on the left
and completion of the square with $\tau_b^2=b\psi(-1)$ on the
right. This again gives $2\sqrt b$.
Combining the factors and using $2^{\omega(q)}\lesssim_\eps q^\eps$
proves \eqref{kloosterman}. The modulus one is immediate.

For $1\le Q_1\lesssim R$ we have
\begin{equation}\label{badmod}
\sum_{q\sim Q_1}\sqrt{q_2}\lesssim_\eps R^\eps Q_1 .
\end{equation}
Indeed, overcounting by all possible $q_1$ leaves the sum of
$q_2^{-1/2}$ over allowed $q_2$, times $2Q_1$. Primes dividing
$2n\det A$ give a product of $(1-b^{-1/2})^{-1}$ which is
$O_\eps(R^\eps)$ by the divisor bound. The remaining primes occur
to powers at least two. An integer with all exponents at least two
is a square times the cube of a squarefree integer. The sum of its
inverse square root up to $2Q_1$ is therefore $O(\log(2Q_1))$.
As usual we reduce the small exponents before absorbing logarithms.

\subsection{A bound with a small power loss}\label{power}
We record the argument on ellipsoids since we shall need the
same input for a fixed integral form as for the sphere.
For a dyadic pair $q\sim Q_1$, $1+R^2|\tau|\sim T$, the
corresponding kernel, taken either on the cores or on their
complements in the arcs, satisfies
\begin{equation}\label{arcbound}
\|K_{Q_1,T}\|_\infty
\lesssim_\eps R^{D-2+\eps} Q_1^{-(D-3)/2} T^{-\alpha}.
\end{equation}
This follows from \eqref{poisson}--\eqref{badmod} and the length
$O(T/R^2)$ of integration, since the core condition is independent
of $a$. Here and below dyadic parameters start at one.

Set $p_0=2(D-1)/(D-3)$ and $p_s=2(D+1)/(D-1)$. We prove
\begin{equation}\label{basebound}
\|E_{Q,n}a\|_{p_0}\lesssim_\eps
R^{\alpha-D/p_0+\eps}\|a\|_2 .
\end{equation}
Fix a small absolute constant $c_0>0$. The parts outside the
cores and all cores with $q>c_0R$ have total supremum norm
$O_{\eps,c_0}(R^{(D-1)/2+\eps})$ by \eqref{arcbound}, since
$Q_1 T\gtrsim c_0 R$ on them. Split the other cores into the
same dyadic pairs and denote each piece by $U$.
The Fourier multiplier at $k$ equals
$$
\varrho(k/R)\sum_{q\sim Q_1,\ q\le c_0R}
c_q(\Delta)\int_{\substack{|\tau|\le1/(2qN)\\1+R^2|\tau|\sim T}}
e(\tau\Delta)\dd\tau,\quad
\Delta=Q(k)-n,
$$
where $c_q(b)=\sum_{a\bmod q}^* e_q(ab)$.
For $\Delta\ne0$, the Ramanujan sum bound $|c_q(\Delta)|\le(q,\Delta)$
gives a multiplier bound $O_\eps(R^\eps Q_1 T/R^2)$, since
$|\Delta|\lesssim R^2$ on the support and
$$
\sum_{q\sim Q_1}(q,\Delta)\le
\sum_{\substack{b\mid\Delta\\b\le2Q_1}}b\lfloor2Q_1/b\rfloor
\le 2Q_1\tau(|\Delta|),
$$
where $\tau$ on positive integers denotes the divisor function. For $\Delta=0$ the multiplier is
a constant $\lambda_U\ge0$ on the level. Its sum over these
pieces is at most $\sum_{q\le c_0R}\varphi(q)/(qN)\le2c_0$.

For $F=E_{Q,n}a$ with $\|a\|_2=1$ let $E=\{|F|>A_0\}$ and
$G=\one_E F/|F|$, defined to be zero off $E$. Write
$Z=\langle K*G,G\rangle$. Parseval and Cauchy--Schwarz give
$$
A_0^2|E|^2\le|\langle F,G\rangle|^2
\le\sum_{k\in S_{Q,n}}|\widehat G(k)|^2=Z .
$$
We bound $|\langle U*G,G\rangle|$ by the minimum of
$\|U\|_\infty |E|^2$ and $C_\eps R^\eps Q_1 T |E|/R^2+\lambda_U Z$.
Using $\min(a,b+c)\le \min(a,b)+c$ and the geometric mean with
weight $2/p_0$ on the second entry gives
$$
|\langle U*G,G\rangle|
\lesssim_\eps R^{D-2-2D/p_0+\eps}|E|^{2-2/p_0}+\lambda_U Z
$$
where the coefficient of $\lambda_U Z$ can be taken to be exactly one.
In fact the exponents of $Q_1$ and $T$ in the geometric mean are
$-(D-3)(1-2/p_0)/2+2/p_0=0$ and
$-\alpha(1-2/p_0)+2/p_0=-1/(D-1)$, respectively.
Choose $c_0<1/8$. If $A_0>R^{(D-1)/4+\eta}$ for a fixed small
$\eta>0$, absorb both the level terms and the contribution
outside these cores by taking $\eps<\eta$. Summing the dyadic
bounds and raising to the power $p_0/2$ gives
$$
A_0^{p_0}|E|\lesssim_\eta R^{\alpha p_0-D+O_D(\eta)} .
$$
Only $O(\log R)$ dyadic levels are needed above this cutoff by
the trivial polynomial bound on $|F|$.
For lower values apply \cite[Theorem~2.2]{Dec} to the compact ellipsoid $Q=1$,
whose second fundamental form is positive definite with a suitable choice of normal.
The points $k/R$ are $R^{-1}$-separated. With $\delta=R^{-2}$, the exponent of
$\delta$ at $p_s$ in that theorem is zero apart from an arbitrarily small loss.
For every ball $B_L$ of radius $L\gtrsim R^2$ we obtain
$$
\left(\frac1{|B_L|}\int_{B_L}|F(x/R)|^{p_s}\dd x\right)^{1/p_s}
\lesssim_\eta R^\eta .
$$
Let $L$ tend to infinity with $R$ fixed. The period cubes have side $R$ and the
fraction of the ball in partial boundary cubes tends to zero, so
$\|F\|_{p_s}\lesssim_\eta R^\eta$. The equality
$$
(p_0-p_s)(D-1)/4=\alpha p_0-D
$$
bounds the low part by the same power of $R$. As $\eta$ is
arbitrary, this proves \eqref{basebound}.

\section{Removing the small power loss}\label{remove}
\subsection{The reduced spatial fraction}
Write
$$
\Sigma=\begin{cases}
\sigma_{-1}(n),&D=4,\\
1,&D\ge5 .
\end{cases}
$$
For every finite $p>2D/(D-2)$ we construct a splitting of the exact kernel
such that for some $\gamma=\gamma(p,D)>0$,
\begin{equation}\label{split}
\|K_0*\|_{p'\to p}\lesssim_p\Sigma R^{D-2-2D/p},\quad
\|K_1\|_\infty\lesssim_p R^{D-2-\gamma}.
\end{equation}
Choose an integer $r>p/(p-2D/(D-2))$ and then take
$0<\delta_0<\min(1/3,1/(2r))$. Keep in $K_0$ the terms with
$q\le R^{\delta_0}$ and $1+R^2|\tau|\le R^{\delta_0}$.
The retained ranges lie inside the cores. The other terms satisfy
the required bound for $K_1$ by \eqref{arcbound}, for example with
$\gamma=\delta_0/3$.

For a shift in \eqref{poisson} let $d$ be the reduced denominator of
$h/q$. Write $q=dv$, $h=vj$, with the coordinates of $j$ together
primitive modulo $d$. Group the terms in $K_0$ by
\begin{equation}\label{groups}
d\sim J,\quad g=(d,v)\sim G,\quad 1+R^2|\tau|\sim T.
\end{equation}
We denote one such block by $U$. The spatial pointwise estimate is
\begin{equation}\label{supblock}
\|U\|_\infty\lesssim_\eps
\Sigma R^{D-2}J^\eps(JGT)^{-\alpha}.
\end{equation}
For fixed $d,j$ and $v$ the relevant coefficient is
$$
q^{-D}\sum_{a\bmod q}^*e_q(-na)S_q(a,vj).
$$
For $D\ge5$ its modulus is $O(q^{-\alpha})$ by \eqref{gauss}.
For fixed $d$ we sum over $g\mid d$, $g\sim G$, and $g\mid v$.
Since $\alpha>1$, the resulting bound is
$O_\eps(J^\eps(JG)^{-\alpha})$.

For $D=4$, let $\mathcal B$ be the primes dividing $2\det A$.
Write $v=v_b v_c$ with $v_b$ supported on $\mathcal B$ and
$v_c$ prime to all its members. We show that $S_q(a,vj)$ depends
on the reduced numerator only through $a\bmod d v_b$.
This is immediate at prime powers supported on $\mathcal B$.
At an odd prime $l\notin\mathcal B$, with
$l^i\Vert d$, $l^{j'}\Vert v$,
complete squares over $\Z/l^{i+j'}\Z$. The quadratic Gauss
factor is independent of the unit numerator because the rank is
four. Indeed the form is diagonalizable with unit diagonal entries
and the dependence on the numerator is either trivial or a quadratic
character to the fourth power. For a unit $c$, this follows by summing the last
digit in $\sum_{x\bmod l^a} e_{l^a}(cx^2)$ when $a\ge2$. Writing
$x=y+t l^{a-1}$, the sum in $t$ imposes $l\mid y$, leaving $l$ times the sum
at exponent $a-2$. The exponent-one Gauss sum has dependence $(c/l)$,
the Legendre symbol. In the remaining phase, the dual quadratic form
of the shift vector is divisible by $l^{2j'}$. The phase thus
requires at most $a\bmod l^i$. The unit factors in the Chinese
remainder theorem are fixed independently of $a$.

For each unit class $b\bmod d v_b$ we have
\begin{equation}\label{mob}
\left|\sum_{\substack{a\bmod q\\(a,q)=1\\a\equiv b\bmod d v_b}}
e_q(-na)\right|\le \sigma_1((n,v_c)).
\end{equation}
Indeed, expand the coprimality with $v_c$ by M\"obius inversion.
A divisor $l\mid v_c$ requiring $l\mid a$ must be coprime to
$d v_b$. The two congruences then give a single class modulo $ld v_b$.
The sum over lifts vanishes unless $v_c/l\mid n$, and otherwise
has modulus $v_c/l$. This proves \eqref{mob}.

Write $g=g_b g_c$ with the same convention as for $v$. By
\eqref{gauss} and \eqref{mob}, the sum of the coefficient bounds at
fixed $d,j,g$ is at most a constant times
$$
\frac1d\sum_{\substack{g_b\mid v_b\\v_b\ \mathrm{supported\ on}\ \mathcal B}}
\frac1{v_b}
\sum_{g_c\mid v_c}\frac{\sigma_1((n,v_c))}{v_c^2}
\lesssim_\eps \frac{\Sigma d^\eps}{dg}.
$$
The first sum is $O_{A}(1/g_b)$. For the second, dropping the
restriction on the prime factors, use
$$
\begin{aligned}
\sum_{a\mid n}\frac{a\zeta(2)}{[a,g_c]^2}
&\le\frac{\zeta(2)}{g_c^2}
\sum_{b\mid g_c} b^2 \sum_{\substack{a\mid n\\b\mid a}}\frac1a
\le\frac{\zeta(2)\sigma_1(g_c)}{g_c^2}\Sigma ,
\end{aligned}
$$
where $[a,g_c]$ denotes the least common multiple.
Summing over divisors $g$ in the chosen range gives the same
coefficient bound as in higher dimensions, with the factor $\Sigma$.

Distinct reduced fractions $j/d$ with $d\sim J$ are separated
by at least $1/(4J^2)$. Since $J^2T\le R^{3\delta_0}\le R$,
the spatial decay in \eqref{decay} sums to a constant after the
factor $R^D T^{-D/2}$ is removed. Integrate over length $O(T/R^2)$.
This proves \eqref{supblock} in all dimensions under consideration.

\subsection{The complete multiplier}
Before estimating the convolution operator, we must control the Fourier
multiplier of a block, including at frequencies on the level. For fixed
$d,v$ first include all fractions of denominator dividing
$d$. Their measure, after summing over the time numerators, has
Fourier multiplier
\begin{align}
B_{d,v}(k)
&=q^{-D}\sum_{a\bmod q}^*e_q(-na)
\sum_{j\bmod d} S_q(a,vj)e_d(-k\cdot j)\notag\\
&=v^{-D}\sum_{w\bmod v}c_q\left(Q(k+dw)-n\right).
\label{ramsum}
\end{align}
Orthogonality in $j$ imposes $z\equiv k\bmod d$ in the sum defining
$S_q$, leaving $z=k+dw$ with $w\bmod v$. This proves the second equality.
Set $u=v/g$ and in dimension four factor $u=u_b u_c$ as for $v$.
Define
\begin{equation}\label{localweight}
W_n(u)=\begin{cases}
u_b^{-1}u_c^{-2}\sigma_1((u_c,n)),&D=4,\\
u^{-\alpha},&D\ge5.
\end{cases}
\end{equation}
In both cases $\sum_{u\ge1}W_n(u)\lesssim_{A,D}\Sigma$, by a divisor
sum and a convergent geometric series at each of the finitely
many bad primes for $D=4$. Furthermore $W_n(u')\le W_n(u)$ if $u\mid u'$,
as follows prime by prime from \eqref{localweight}. At a good prime $l$ in
dimension four, raising the exponent by one multiplies the numerator
$\sigma_1((u_c,n))$ by at most $l+1$ and the denominator by $l^2$.

\begin{lemma}\label{arith}
For every $k$, including $Q(k)=n$, we have
$$
|B_{d,v}(k)|\lesssim (dg,\Delta)W_n(u),
\quad \Delta=Q(k)-n .
$$
Here $(a,0)=a$ for $a>0$.
\end{lemma}
\begin{proof}
Factor \eqref{ramsum} by the Chinese remainder theorem.
At a prime $l$ with $l^i\Vert d$, $l^b\Vert v$ the local factor
is, after absorbing the unit part of $d$ into $w$,
$$
l^{-Db}\sum_{w\bmod l^b}
c_{l^{i+b}}\left(\Delta+2l^i (Ak)\cdot w+l^{2i}Q(w)\right).
$$
If $b\le i$ the quadratic term disappears. Expanding the Ramanujan
sum, the linear average vanishes unless $l^b$ divides $2Ak$
coordinatewise. When this holds the answer is $c_{l^{i+b}}(\Delta)$,
which gives the required bound.

Let $b>i$. Translation in one coordinate by $l^{b-i}$ in the
expanded sum forces $l^i\mid2Ak$. The varying part of the argument
is now divisible by $l^{2i}$. The Ramanujan sum vanishes unless
$l^{2i}\mid\Delta$, since $i+b-1\ge2i$. When this divisibility
holds, write $a=b-i$. Dividing the argument by $l^{2i}$ gives
the local factor
$$
l^{2i}l^{-Da}\sum_{w\bmod l^a}
c_{l^a}\left(Q(w)+(2Ak/l^i)\cdot w+\Delta/l^{2i}\right).
$$
By \eqref{gauss} it is bounded by
$C_l l^{2i-\alpha a}$ where $C_l=1$ for $l\nmid2\det A$
and $C_l$ is bounded in terms of $A$ at all remaining primes.
This proves the assertion for $D\ge5$.

For $D=4$ and $l\nmid2\det A$ we also have $l^i\mid k$
and $l^{2i}\mid n$. Translate $w$ by $k/l^i$. The quadratic
Gauss sum in four variables is independent of the unit numerator,
so the bound becomes
$$
l^{2i-2a}|c_{l^a}(-n/l^{2i})|
\le l^{2i-2a}\sigma_1((l^a,n)).
$$
At each bad prime the earlier estimate $C_l l^{2i-a}$ is exactly
what is needed for the factor $u_b^{-1}$. Multiplication gives
the result since $\prod_l C_l$ is bounded in terms of $A$.
\end{proof}

For the measure restricted to denominator exactly $d$, the multiplier
$B^*_{d,v}(k)$ is the sum of $\mu(b)B_{d/b,vb}(k)$ over $b\mid d$,
where $\mu$ is the M\"obius function. If $g'=(d/b,vb)$, then
$(d/b)g'\mid dg$ and $u\mid vb/g'$ since $g'\mid bg$. Indeed $g'$ divides both $bd$ and $bv$.
In particular $W_n(vb/g')\le W_n(u)$.
Lemma~\ref{arith} and the divisor bound therefore give
\begin{equation}\label{prim}
|B^*_{d,v}(k)|\lesssim_\eps d^\eps (dg,\Delta)W_n(u).
\end{equation}

\subsection{A truncated divisor moment}
In the block $U$ of \eqref{groups} the time integral at frequency
$k$ has modulus at most $C T R^{-2}|\varrho(k/R)|$.
Use \eqref{prim} and sum over $v=gu$ first. Grouping $d,g$
by $m=dg$ leaves at most $O_\eps(m^\eps)$ choices per $m$.
For $A_0=4JG$ and $D_B(t)=\#\{b\le B:b\mid t,\ b\in\N\}$,
where $D_B(0)=\lfloor B\rfloor$, we obtain
\begin{align}
|\widehat U(k)|
&\lesssim_\eps \Sigma\,\one_{|k|\le CR}
T R^{-2}(JG)^\eps\sum_{m\le A_0}(m,\Delta)\notag\\
&\lesssim_\eps \Sigma\,\one_{|k|\le CR}
T R^{-2}(JG)^{1+\eps}D_{A_0}(\Delta).
\label{blockmult}
\end{align}
The last step uses
$\sum_{m\le A_0}(m,\Delta)\le\sum_{b\le A_0,\,b\mid\Delta}
b\lfloor A_0/b\rfloor$, also valid at $\Delta=0$.

The estimate we need, valid for $B^r\le R$ and $B\ge1$, is
\begin{equation}\label{moment}
\sum_{|k|\le CR}D_B(Q(k)-n)^r
\lesssim_{r,\eps} R^D B^\eps .
\end{equation}
Indeed a tuple of divisors in this expansion has least common
multiple $l\le B^r$, and there are at most $\tau(l)^r$ tuples
with a given $l$, where $\tau(l)$ counts divisors.
The number of solutions to $Q(k)\equiv n\bmod l$ modulo $l$ is
at most
$$
C_A l^{D-1}\sum_{d\mid l}\varphi(d)d^{-D/2}
\lesssim_\eps l^{D-1+\eps}.
$$
To see this, expand the congruence by additive characters, group
them by reduced denominator and use \eqref{gauss} at each such
denominator. There are $O((R/l)^D)$ lifts per class in the box.
Summing $R^D\tau(l)^r l^{-1+\eps}$ and decreasing $\eps$ gives
\eqref{moment}. The estimate includes the level $Q(k)=n$ itself.
Here $JG\le R^{\delta_0}$ since $dg\mid q$, so $A_0^r\le R$
for sufficiently large $R$.

\subsection{Interpolation and large values}
Let $s=2r/(r-1)$, so $1/r+2/s=1$. Hausdorff--Young twice and
H\"older, followed by \eqref{blockmult} and \eqref{moment}, give
$$
\|U*\|_{s'\to s}\le\|\widehat U\|_{\ell^r}
\lesssim_{\eps,r}\Sigma R^{-2+D/r} (JG)^{1+\eps} T .
$$
Our choice of $r$ gives $\alpha>(1+\alpha)s/p$ and hence $s<p$.
This choice is possible precisely for $p>2D/(D-2)$.
Interpolating with \eqref{supblock}, giving the displayed bound
weight $s/p$, yields
$$
\|U*\|_{p'\to p}
\lesssim_{\eps,r}\Sigma R^{D-2-2D/p}
(JGT)^{-\alpha+(1+\alpha)s/p+\eps}.
$$
Taking $\eps$ small makes all three dyadic sums convergent.
This proves \eqref{split}.

Let $p_1\ge2D/(D-2)$ and $p_1<p<\infty$, and suppose the estimate
\eqref{powerinput} holds at $p_1$. Take $F=E_{Q,n}a$ for
$\|a\|_2=1$ and write
$$
E=\{|F|>R^{\alpha-\gamma/4}\},\quad
G=\one_E F|F|^{p-2},\quad I_p=\int_E |F|^p .
$$
Using \eqref{split}, Cauchy--Schwarz on the level and
$\|G\|_1\le R^{-\alpha+\gamma/4} I_p$, we obtain
$$
I_p^2\le\langle K*G,G\rangle\lesssim_p
\Sigma R^{D-2-2D/p} I_p^{2-2/p}+R^{-\gamma/2}I_p^2 .
$$
Absorbing the last term gives $I_p\lesssim_p\Sigma^{p/2}R^{\alpha p-D}$.
On the complement, \eqref{powerinput} gives
$$
\int_{\T^D\setminus E}|F|^p
\lesssim_\eps R^{\alpha p-D-\gamma(p-p_1)/4+\eps}.
$$
Take $\eps<\gamma(p-p_1)/4$. This proves Theorem~\ref{upgrade}.
Together with \eqref{basebound} it gives Theorem~\ref{main}
for finite $p$. For both theorems the case $p=\infty$ follows from any
finite $p>p_1$ in the corresponding range. Indeed all frequencies have
$|k|\lesssim_Q R$, so Bernstein's inequality contributes precisely $R^{D/p}$.

\section{Restriction below six in four variables}\label{counts}

Let $D=4$ and $S=S_{Q,n}$. For $X\subset S$ write
$$
M=|X|,\quad H(x)=\sum_{k\in X} e(k\cdot x),\quad
E_j(X)=\int_{\T^4}|H(x)|^{2j}\dd x\quad (j\ge1).
$$
We need a fourth moment bound for the entire level and an estimate
for the sixth moment of a subset in terms of its fourth moment.
Both use a uniform bound for the number of lattice points on a
plane section. We write $\langle x,y\rangle=x^{\mathsf T}Ay$
and allow constants to depend on $A$.

\subsection{Plane sections and representations of ternary forms}

Suppose that a plane in $\R^4$ is given by two independent affine
equations with integer coefficients, including the constant terms,
of size at most $(2R)^C$. Its intersection with $S$ contains
$O_{C,\eps}(R^\eps)$ points. Indeed, solve for two coordinates
using a nonzero minor. Substitution in $Q=n$ and clearing
denominators give an equation in the remaining coordinates $s,t$
of the form
$$
as^2+2bst+ct^2+2ds+2et+f=0,\quad a>0,\quad m=ac-b^2>0.
$$
The coefficients are integers of size $(2R)^{O_C(1)}$.
The map $(s,t)\mapsto (U,V)=(mt+ae-bd,as+bt+d)$ is injective
and gives
$$
U^2+mV^2=(ae-bd)^2+m(d^2-af).
$$
A nonpositive right hand side gives at most one solution.
For a positive right hand side $N$, the algebraic integer
$U+V\sqrt{-m}$ generates an ideal of norm $N$ in the ring of
integers of $\mathbb Q(\sqrt{-m})$. By prime ideal factorization
there are at most $\tau(N)$ such ideals, since a prime power
$p^j$ contributes at most $j+1$ choices. Each principal ideal has
at most six generators. The divisor bound proves the assertion uniformly
in the plane. Since $|k|\lesssim R$ on $S$, fixing two coordinates
gives
\begin{equation}\label{shellsize}
|S|\lesssim_\eps R^{2+\eps}.
\end{equation}

For a positive definite symmetric integral $3\times3$ matrix $T$,
let $D_2(T)$ be the greatest common divisor of all its $2\times2$
minors. For the identity form the next bound is the estimate for ternary
representations in Bourgain and Demeter \cite{BDmass}. We give a lattice proof for fixed
$A$ and shall apply it to diagonal $T$.

\begin{lemma}\label{gram}
For every such $T$ and every $\eps>0$,
$$
\#\{L\in\operatorname{Mat}_{4\times3}(\Z):
L^{\mathsf T} A L=T\}
\lesssim_\eps (\det T)^\eps D_2(T).
$$
\end{lemma}

\begin{proof}
Let $\Gamma$ be $\Z^4$ with Gram matrix $A$ and let $\Lambda$
be the lattice with a specified basis of Gram matrix $T$.
For a lattice $F$ write $F^\vee$ for its dual in its rational span.
A matrix counted in the lemma gives an isometric embedding
$\iota$ of $\Lambda$ into $\Gamma$. Pulling back the intersection
of $\Gamma$ with the rational span of $\iota(\Lambda)$ gives
an integral lattice
$$
\Lambda\subset\Lambda'\subset\Lambda^\vee.
$$
Thus the number of possibilities for $\Lambda'$ is at most the
number of subgroups of $\Lambda^\vee/\Lambda$. The embedding of
$\Lambda'$ in $\Gamma$ is primitive, that is, its image contains
all points of $\Gamma$ in its rational span.

We first bound the number of subgroups. Write the $p$-part of
$\Lambda^\vee/\Lambda$ as a sum of cyclic groups of orders
$p^{a_1},p^{a_2},p^{a_3}$, with $0\le a_1\le a_2\le a_3$.
For $i\ge1$ let $v_i$ count the factors of order at least $p^i$.
Fix an isomorphism type $F$ of subgroup and define $u_i$ for $F$
in the same way. The elements of $F$ killed by $p$ form a
subspace of the corresponding space for the ambient group,
so $u_1\le3$. The number of homomorphisms from $F$ to the
$p$-part is $p^{\sum_i u_i v_i}$, since a pair of cyclic factors
of orders $p^j,p^k$ contributes $p^{\min(j,k)}$.
Each subgroup of type $F$ is the image of exactly
$|\operatorname{Aut}F|$ injections from $F$, and
$$
|\operatorname{Aut}F|\gtrsim p^{\sum_i u_i^2}.
$$
Indeed the right hand power counts all endomorphisms.
The matrix of a uniformly chosen endomorphism on $F/pF$ is
block triangular when the cyclic factors are ordered by size.
The diagonal blocks for factors of equal order are independent
uniform matrices over $\Z/p\Z$. Their total size is at most
three, so all are invertible with probability bounded below by
an absolute positive constant. Surjectivity modulo $p$ implies
surjectivity on $F$ by successive lifting.

It follows that the number of subgroups of type $F$ is at most
a constant times $p^{a_1+a_2}$, since
$$
\sum_i u_i(v_i-u_i)\le\sum_i\lfloor v_i^2/4\rfloor=a_1+a_2.
$$
There are at most $(1+a_3)^3$ types. By the Smith normal form,
$p^{a_1+a_2}$ is the $p$-part of $D_2(T)$. Multiplying over
$p\mid\det T$ and using the divisor bound gives at most
$O_\eps((\det T)^\eps D_2(T))$ choices for $\Lambda'$.

Fix $\Lambda'$ and write $B=(\Lambda')^\vee/\Lambda'$,
$\Delta=\det A$. Identify $\Lambda'$ with its image for the
moment. Its orthogonal complement in $\Gamma$ is a primitive
lattice $\Z v$ of rank one. Write $t=Q(v)$ and
$F_0=\Lambda'\perp\Z v$. Since $F_0\subset\Gamma\subset F_0^\vee$,
we have
$$
\Gamma/F_0\ \subset\ F_0^\vee/F_0
=B\oplus((\Z v)^\vee/\Z v).
$$
Both projections on this subgroup are injective. For example,
if the first component vanishes, subtracting a vector in
$\Lambda'$ leaves a point of $\Gamma$ in the rational span
of $v$, hence in $\Z v$. The other projection uses the
primitivity of $\Lambda'$.

The second factor is cyclic of order $t$. Thus $\Gamma/F_0$
is the graph of an isomorphism between cyclic subgroups of
order $h=[\Gamma:F_0]$. Taking determinants gives
$$
\frac{|B|}{h}\frac{t}{h}=\Delta.
$$
Both factors are integers, so there are $O_A(1)$ choices of
$h,t$ for this $B$. The first projection contains $\Delta B$,
and $|B/\Delta B|\le\Delta^3$. This leaves $O_A(1)$ choices
for the projected subgroup. The cyclic group of order $t$
has a unique subgroup of order $h$.

Choose a representative $b\in(\Lambda')^\vee$ of a generator
of the first projection. Its image under the isomorphism is
$uv/h$ modulo $\Z v$ for some unit $u$ modulo $h$.
Integrality of the squared length of $b+uv/h$ requires
$$
(t/h)u^2\equiv-h\langle b,b\rangle\pmod h.
$$
Here $h\langle b,b\rangle$ is integral since $hb\in\Lambda'$.
Dividing out $(t/h,h)\le\Delta$ when the congruence is soluble
leaves a square root of a unit modulo $h/(t/h,h)$. There are
at most two roots at each odd prime power and at most four
at a power of two. Each root modulo the reduced modulus has at
most $\Delta$ lifts modulo $h$. Thus the number of graphs is
$O_{A,\eps}(h^\eps)$, including the trivial graph when $h=1$.

For each $t$ we can now work in the abstract orthogonal sum
of $\Lambda'$ and a rank one lattice of Gram matrix $(t)$.
The inverse image of a graph under $F_0^\vee\to F_0^\vee/F_0$
determines the lattice containing this sum. If it is isometric
to $\Gamma$, the number of isometries onto $\Gamma$ equals
$|\operatorname{O}(\Gamma)|$, which is finite by positive
definiteness. Restricting to the specified basis of $\Lambda$
recovers the matrices $L$. Since $h\le|B|=\det T/[\Lambda':\Lambda]^2$, the two
counts give the lemma upon decreasing $\eps$.
\end{proof}

\subsection{The fourth moment of the full level}

Bourgain and Demeter proved the following estimate for the sphere
in \cite{BDfour}. For general $A$ we count orthogonal
triples by their squared lengths. When the common divisors of
these lengths are large, it is useful to fix two points of the
original quadruple first.

\begin{proposition}\label{fullfour}
For every $\eps>0$ we have
$$
E_2(S)\lesssim_\eps R^{4+\eps}.
$$
\end{proposition}

\begin{proof}
By orthogonality $E_2(S)$ counts ordered quadruples
$x+y=z+w$ in $S$. Let
$$
u=x+y,\quad v=x-z,\quad t=y-z.
$$
The vectors $2x,2y,2z,2w$ are respectively
$u+v-t,u-v+t,u-v-t,u+v+t$. Since these four vectors have
the same squared length $4n$, the three vectors $u,v,t$ are
pairwise orthogonal for $\langle\cdot,\cdot\rangle$ and
$$
a=Q(u),\quad b=Q(v),\quad c=Q(t),
\quad a+b+c=4n.
$$
If one vector vanishes, the quadruples contribute at most
$3|S|^2$, which suffices by \eqref{shellsize}. Henceforth
$a,b,c$ are positive. For fixed lengths, Lemma~\ref{gram}
with $T=\diag(a,b,c)$ bounds the number of triples, and hence
of quadruples, by $O_\eps(R^\eps\gcd(ab,ac,bc))$.

Write $g=\gcd(a,b,c)$, $a=ga_1$, $b=gb_1$, $c=gc_1$ and set
$$
N=4n/g,\quad d=(a_1,b_1),\quad e=(a_1,c_1),\quad f=(b_1,c_1).
$$
The integers $d,e,f$ are pairwise coprime. At each prime at
least one of $a_1,b_1,c_1$ is a unit, so
$\gcd(ab,ac,bc)=g^2def$. Since $a_1+b_1+c_1=N$,
$$
\begin{aligned}
a_1&\equiv0\pmod{de},& a_1&\equiv N\pmod f,\\
b_1&\equiv0\pmod{df},& b_1&\equiv N\pmod e.
\end{aligned}
$$
For fixed $g,d,e,f$, each of $a_1,b_1$ lies in a single
residue class modulo $def$. If $def\le N$, there are
$O((N/(def))^2)$ possible triples of lengths. The contribution
in this range is at most a constant times
$$
R^\eps\sum_{g\mid4n}g^2 N^2
\sum_{def\le N}\frac{1}{def}
\lesssim R^\eps n^2\tau(4n)\log^3(2n).
$$

For $def>N$ the bound for the number of residue classes no longer
offsets the factor $def$ from the representation count. This range can occur.
For $A=\diag(15,21,35,1)$ take the four points $(1,\pm1,\pm1,0)$ on the
level $71$, with $x,y$ opposite vertices and $z,w$ the two others. Then
$\{a,b,c\}=\{60,84,140\}$, $g=4$ and $def=105>N=71$.

In this range fix $x,y$. Then $a$ is fixed
and $0<a<4n$. The conditions
$$
g\mid4n,\quad d,e\mid a/g,\quad
f\mid(4n-a)/g
$$
allow $O_\eps(R^\eps)$ choices of $g,d,e,f$. For each choice
the congruences for $b_1$ determine at most one integer in
$(0,N)$. Thus $b,c$ are determined, and $z\in S$ satisfies
$$
\langle x,z\rangle=n-b/2,\quad
\langle y,z\rangle=n-c/2.
$$
These equations are independent since $x,y$ have equal positive
length and $x\ne\pm y$. After multiplication by two they have
integer coefficients of size $O_A(R^2)$. The plane section
bound gives $O_\eps(R^\eps)$ choices for $z$, and $w$ is then
fixed. Summing over $x,y$ and applying \eqref{shellsize}
proves the proposition, after decreasing the small exponents
in both ranges.
\end{proof}

\subsection{The sixth moment of a subset}

We adapt the incidence argument of Mudgal
\cite[Lemmas~3.2 and 6.3]{Mudgal} to the third additive energy of an ellipsoid. The plane section bound
above controls the number of translates of the ellipsoid
through three prescribed points.

\begin{lemma}\label{inc}
For every $X\subset S$ and every $\eps>0$,
\begin{equation}\label{mud}
E_3(X)\lesssim_\eps R^\eps
\left(M^{29/8} E_2(X)^{1/4}+M^4\right).
\end{equation}
\end{lemma}

\begin{proof}
We may assume $M>0$. Write $jX$ for the $j$-fold sumset and
$r_j(u)$ for the number of ordered representations of $u$ as
a sum of $j$ elements of $X$. Then
$$
\|r_j\|_1=M^j,\quad \|r_j\|_2^2=E_j(X),\quad
\|r_j\|_\infty\le M^{j-1}.
$$
In counting equal sums of three elements, separate the last
summand on one side and allow it to range over $S$. This gives
$$
E_3(X)\le\sum_{u\in 2X}\sum_{v\in 3X}
r_2(u)r_3(v)\one_{Q(u-v)=n}.
$$

For $P\subset 2X$ and $Y\subset 3X$, let $I(P,Y)$ count
pairs $(u,v)\in P\times Y$ with $u$ on the real ellipsoid
$Q(u-v)=n$ centered at $v$. Three distinct collinear points
cannot lie on one such ellipsoid. For three noncollinear points
$u_1,u_2,u_3$, subtraction gives two independent equations
for a common center,
$$
2\langle u_i-u_1,v\rangle=Q(u_i)-Q(u_1),\quad i=2,3.
$$
Translating by $u_1$, the possible centers give points of $S$
in a plane with integer coefficients of size $O_A(R^2)$.
Thus the incidence graph contains no $K_{3,t}$ for some
$t\lesssim_\eps R^\eps$, uniformly in $P,Y$. The incidence
theorem in \cite[Lemma~3.2]{Mudgal}, with dimension four,
degree two and three points on the first side, yields
$$
I(P,Y)\lesssim_\eps R^\eps
\left(|P|^{9/11}|Y|^{8/11}+|P|+|Y|\right).
$$
Here the factor $t$ and the small power of $|P|$ in that
theorem are absorbed by decreasing the exponents, since
$|P|\lesssim R^4$. More explicitly, that bound has a factor $3t$ and
exponents $(4-1)3/(4\cdot3-1)+\eps$ and $4(3-1)/(4\cdot3-1)$.
The ellipsoids with distinct centers are distinct degree-two varieties.

For dyadic $L,J\ge1$ let $P_L=\{u:L\le r_2(u)<2L\}$
and $Y_J=\{v:J\le r_3(v)<2J\}$. On these sets the weighted
sum is bounded by $4LJ I(P_L,Y_J)$. For the first term use
$$
\begin{aligned}
L|P_L|^{9/11}
&=(L^2|P_L|)^{2/11}(L|P_L|)^{7/11}
\le E_2(X)^{2/11}M^{14/11},\\
J|Y_J|^{8/11}
&=(J^2|Y_J|)^{3/11}(J|Y_J|)^{5/11}
\le E_3(X)^{3/11}M^{15/11}.
\end{aligned}
$$
The linear terms give $LJ|P_L|\le M^2\|r_3\|_\infty\le M^4$
and $LJ|Y_J|\le M^3\|r_2\|_\infty\le M^4$ for nonempty
sets. There are $O(\log^2(2R))$ pairs of nonempty classes.
After summation we obtain
$$
E_3(X)\lesssim_\eps R^\eps
\left(M^{29/11}E_2(X)^{2/11}E_3(X)^{3/11}+M^4\right).
$$
If the first term in parentheses dominates, divide by
$E_3(X)^{3/11}$ and raise to the power $11/8$.
The second term already gives the required bound when it
dominates. Decreasing $\eps$ gives \eqref{mud}.
\end{proof}

\subsection{A decomposition at the square root scale}\label{square}
We continue with $D=4$. Use the Farey cores of Section~\ref{kernel}
and sort the entire core contribution in \eqref{poisson} by
\eqref{groups}. We now include every $q\le N$ and the full core at each $q$.
Write $W=JGT$ for a block $U=U_{J,G,T}$. Let $V$ consist of the
parts outside the cores together with all blocks $W\ge\sqrt R$.
Thus
\begin{equation}\label{scale}
K=V+\sum_{W<\sqrt R} U .
\end{equation}
Here and below this sum runs over triples of dyadic parameters.

\begin{proposition}\label{rootprop}
We have
\begin{equation}\label{vmass}
\|V\|_\infty\lesssim_\eps R^{3/2+\eps}.
\end{equation}
For $W<\sqrt R$ we have
\begin{align}
\|U\|_\infty &\lesssim_\eps R^{2+\eps}/W,\quad
\|U\|_4^4\lesssim_\eps R^{4+\eps}/W,\quad
\|U\|_6\lesssim_\eps R^{4/3+\eps}W^{-1/2}, \label{usizes}\\
|\widehat U(k)|&\lesssim_\eps R^{-2+\eps}
\begin{cases}W,&Q(k)\ne n,\\ W^2,&Q(k)=n.\end{cases}\label{umult}
\end{align}
\end{proposition}

\noindent\textit{A mean bound for the arithmetic factor.}
Write $q=q_bq_c$ with $q_b$ supported on the primes dividing
$2\det A$ and $q_c$ coprime to $2\det A$. Define
$\mathfrak d_q=q_b\gcd(q_c,n)$. For the complete numerator sum we have
\begin{equation}\label{goodmean}
\left|\sum_{a\bmod q}^* e_q(-na)S_q(a,h)\right|
\lesssim_\eps q^{5/2+\eps}\sqrt{\mathfrak d_q},\quad
\sum_{q\le 2P}\mathfrak d_q\lesssim_\eps P R^\eps\quad (1\le P\le R).
\end{equation}
For this estimate
$q_c$ may have arbitrary prime power factors. On $q_c$, completing
squares gives a factor of modulus $q_c^2$ independent of the unit
numerator and a phase linear in its inverse, as in the proof of
\eqref{supblock}. The remaining sum is a Kloosterman sum of
modulus $q_c$ with first argument $-n$ times a unit. Apply the
bound for arbitrary moduli \cite[Corollary~11.12]{IK}. In its notation the
upper bound for the Kloosterman sum with arguments $a,b$ modulo $q_c$ is
$\tau(q_c)q_c^{1/2}(a,b,q_c)^{1/2}$. Here $(a,b,q_c)\le(n,q_c)$,
including when the second argument vanishes. On $q_b$
the trivial bound using \eqref{gauss} is $O(q_b^3)$, proving the
first estimate. For the second use
$$
\sum_{q\le 2P}\mathfrak d_q\le
\sum_{q_b\le2P}q_b\sum_{m\le2P/q_b}\sum_{a\mid(m,n)}a
\le 2P\tau(n)\#\{q_b\le 2P\}.
$$
There are only $O_A((1+\log R)^{O_A(1)})$ possibilities for $q_b$.

\subsection{The large blocks}
Outside the cores \eqref{arcbound} with $Q_1T\gtrsim R$ suffices.
Fix a core block with $W\ge\sqrt R$, an $x$ and further dyadic
ranges $q\sim P$ and $1+R|x-h/q|/T\sim B$. All eligible integer
vectors $(q,h)$ belong to
$$
|q|\le 2P,\quad |qx-h|\le L,\quad L=C BPT/R .
$$
Empty ranges contribute zero. If the span of the eligible vectors has
dimension one, all shifts give the same reduced
fraction $j/d$. For each $g\mid d$ with $g\sim G$, we have $dg\mid q$,
so there are $O_\eps(R^\eps P/(JG))$ possible denominators in total.
Using \eqref{gauss} and summing the numerators absolutely bounds
this contribution by $O_\eps(R^{2+\eps}B^{-10}/W)$.

If the dimension is $r\ge2$, the number of vectors is
$O(B^4P^2T/R)$. Indeed for $L\ge1$ the bound $O(PL^4)$ suffices
since $PT\lesssim R$. For $L<1$, project injectively on the span
to $r$ coordinates including $q$. The projected integer vectors
lie in a symmetric convex body of volume $O(PL^{r-1})$ and span
$\R^r$. Their count is at most a constant times this volume.
To see this, translate a half-open parallelepiped of $r$ independent
vectors in the body by the points in each coset of the lattice
they generate. For each coset the interiors are disjoint and the
union lies in the $(r+1)$-fold dilate. The volume of a parallelepiped
equals the number of cosets in $\Z^r$. This proves the asserted
bound since $PL^{r-1}\le PL$.

For a fixed $q$ at most $O(B^4)$ shifts occur. Cauchy--Schwarz
and \eqref{goodmean} bound the sum of $\sqrt{\mathfrak d_q}$ over the pairs
by $O_\eps(R^\eps B^4P^{3/2}\sqrt{T/R})$. By \eqref{poisson},
\eqref{decay} and \eqref{goodmean} this is multiplied by at most
$$
C_\eps R^{2+\eps}T^{-1}P^{-3/2} B^{-10}.
$$
Summation over $B$ and the remaining parameters proves \eqref{vmass}.

\subsection{The fourth moment of a small block}
Let $W<\sqrt R$. The supremum bound in \eqref{usizes} follows
from \eqref{supblock} since $J^2T\le W^2\le R$. The proof of
\eqref{blockmult} still applies since we integrate over intervals
of total length $O(T/R^2)$ independently of the numerator for
each $q$. This gives \eqref{umult} by the divisor bound for
$0<|\Delta|\lesssim R^2$ and $D_{4JG}(0)\le4JG$ on the level.

To save a factor $W$ in the fourth moment, keep $d,g$ fixed and
write $U_{d,g}$ for the corresponding part of $U$. Set $m=dg$,
so that $q=mu$ with $u=v/g$. By \eqref{goodmean},
$\mathfrak d_{mu}\le \mathfrak d_m \mathfrak d_u$ and
$\sum_{u\le R}u^{-3/2}\sqrt{\mathfrak d_u}\lesssim_\eps R^\eps$
by Cauchy--Schwarz on dyadic intervals. Indeed, on $u\sim P$ this sum is
$O_\eps(R^\eps P^{-1/2})$. For each $u$ the core and its intersection with the time block depend only
on $q,T$, so we can use the complete numerator bound.
The shifts at fixed $d$ are $1/d$-separated, and $dT\lesssim\sqrt R$,
so \eqref{decay} sums over these shifts uniformly. Summing over $u$ gives
\begin{equation}\label{fixedg}
\|U_{d,g}\|_\infty\lesssim_\eps
R^{2+\eps}T^{-1}m^{-3/2}\sqrt{\mathfrak d_m}.
\end{equation}
There is also a bound for the second moment. The time integral at $k$ is the integral of $e(\tau\Delta)$
over at most two intervals for fixed $q,T$, times $\varrho(k/R)$.
The length bound is $O(T/R^2)$, and direct integration also gives
$O(1/|\Delta|)$ for $\Delta\ne0$. Thus by \eqref{prim}
and \eqref{localweight},
$$
|\widehat U_{d,g}(k)|\lesssim_\eps
R^\eps\one_{|k|\le CR}\,(m,\Delta)\min(T/R^2,1/|\Delta|),
$$
where the minimum is $T/R^2$ at zero. For $Y\ge m$,
$$
\sum_{|\Delta|\le Y}(m,\Delta)^2
\le\sum_{a\mid m} a^2(1+2Y/a)\lesssim_\eps R^\eps mY .
$$
We have $R^2/T\ge m$ for large $R$. The bound \eqref{shellsize}
holds uniformly with $O_\eps(R^{2+\eps})$ for every level
$0\le n+\Delta\lesssim R^2$. Summing first for $|\Delta|\le R^2/T$
and then in successive dyadic ranges gives, with $Y_0=R^2/T$,
$$
\sum_k|\widehat U_{d,g}(k)|^2
\lesssim_\eps R^{2+\eps}
\left(mY_0\frac{T^2}{R^4}
+\sum_{a\ge0}\frac{m\,2^{a+1}Y_0}{(2^aY_0)^2}\right)
\lesssim_\eps R^\eps mT .
$$
Consequently
$$
\|U_{d,g}\|_2^2\lesssim_\eps R^\eps mT,\quad
\|U_{d,g}\|_4^4\lesssim_\eps R^{4+\eps} \mathfrak d_m/(Tm^2)
$$
by Parseval and \eqref{fixedg}.

We next sum the fourth moments without losing a power of $J$.
Fix $\delta>0$ small and truncate each shift
smoothly to distance at most $2R^\delta T/R$, with cutoff one up
to $R^\delta T/R$. The error in the supremum norm is $O_\delta(R^{-20})$
even after summation, by taking the exponent in \eqref{decay}
sufficiently large. Distinct reduced fractions have separation at
least $1/(4J^2)$, so at most $O(R^{4\delta})$ fractions contribute
at a point. A fixed denominator has $O_\eps(R^\eps)$ divisors $g$.
The fourth power of the sum thus costs a factor
$O_\eps(R^{12\delta+\eps})$ relative to the sum of fourth powers.
If $\widetilde U_{d,g}$ is the truncated sum, the same tail estimate at
fixed $d,g$ gives
$$
|\widetilde U_{d,g}|^4\le 8|U_{d,g}|^4+O_\delta(R^{-80}).
$$
There are at most $O(R^2)$ pairs, so both the individual and the total errors
are negligible. Choose $12\delta$ smaller than the prescribed loss and decrease
the other small exponents accordingly.
Since $JG\le m<4JG$, the divisor bound and
\eqref{goodmean} now give
$$
\|U\|_4^4\lesssim_\eps
\frac{R^{4+\eps}}{T(JG)^2}\sum_{m\le4JG} \mathfrak d_m
\lesssim_\eps R^{4+2\eps}/W.
$$
The sixth moment follows by using the supremum bound twice.
This proves Proposition~\ref{rootprop}.

\subsection{Large values and the level multiplier}\label{mixed}
We prove Theorem~\ref{below}. Write $p_*=62/11$ and $p_s=10/3$.
We first control large values for arbitrary coefficients.

For each fixed $4<p<\infty$, $\eta>0$, $F=E_{Q,n}a$ and $\|a\|_2=1$,
\begin{equation}\label{highmass}
\int_{|F|>R^{3/4+\eta}} |F|^p
\lesssim_{\eta,\eps,p} R^{p-4+\eps}.
\end{equation}
Indeed, for $W<\sqrt R$ let $U^\circ$ be $U$ with the frequencies
on $S$ deleted. By \eqref{shellsize} and \eqref{umult},
$\|U-U^\circ\|_\infty\lesssim_\eps R^\eps W^2$.
Transferring all these differences to $V$ in \eqref{scale}
preserves \eqref{vmass}, and $\|U^\circ\|_\infty\lesssim_\eps
R^{2+\eps}/W$. Interpolating this bound with the multiplier bound
$R^{-2+\eps}W$ yields
$$
\|U^\circ *\|_{p'\to p}
\lesssim_{\eps,p} R^{2-8/p+\eps} W^{-1+4/p}.
$$
With $E=\{|F|>\lambda\}$ and $G=\one_E F/|F|$ as in
Section~\ref{power}, it follows that
$$
\lambda^2|E|^2\le\langle K*G,G\rangle
\lesssim_{\eps,p} R^{3/2+\eps}|E|^2+
R^{2-8/p+\eps}|E|^{2-2/p}.
$$
For $\lambda\ge R^{3/4+\eta}$ absorb the first term and sum the
resulting bounds on dyadic ranges of $\lambda$. This proves
\eqref{highmass}, after decreasing $\eps$.

\subsection{A mixed sixth moment}
Take a nonempty $X\subset S$ and $R>1$. Recall that $H=E_{Q,n}\one_X$
and $M=|X|$. Define $s=\log_R M$ and
$$
H_0=H/\sqrt M,\quad
B=\int |H_0|^4,\quad C=\int |H_0|^6 .
$$
We show that
\begin{equation}\label{moderate}
C\lesssim_\eps R^{36/19+\eps}
\quad (0\le s\le 9/5).
\end{equation}
By decoupling as in Section~\ref{power},
$\int |H_0|^{10/3}\lesssim_\eps R^\eps$. Interpolating gives
$B\lesssim_\eps R^\eps C^{1/4}$ since $4=(3/4)(10/3)+(1/4)6$.
Substitute $E_2(X)=M^2B$ and $E_3(X)=M^3C$ into Lemma~\ref{inc}. Then
$$
C\lesssim_\eps R^\eps (M^{9/8}C^{1/16}+M),\quad
C\lesssim_\eps R^\eps M^{6/5}.
$$
This proves \eqref{moderate} for $s\le30/19$.

For larger $s$ replace one copy of $H$ by the complete sum.
In the resulting count
$$
I=\int K\overline H|H|^4
=\sum_{k\in S}\widehat{H|H|^4}(k)\ge E_3(X),
$$
the Fourier coefficients on the right are nonnegative and their
sum over all frequencies is $M^5$, by evaluation at zero. The contribution to $I$ from
$k\in X$ is exactly $E_3(X)$. Fix $0\le\omega\le1/2$.
Use \eqref{scale} without deleting any frequencies.
For $W<R^\omega$, \eqref{umult} bounds the total contribution
in absolute value by
$$
O_\eps(R^{-2+2\omega+\eps} I+
R^{-2+\omega+\eps}M^5).
$$
Since $-2+2\omega\le-1$, the term involving $I$ is absorbed on the left for
large $R$, uniformly in the choice of $\omega$. The contribution
of $V$ is bounded by
$$
\|V\|_\infty M^{5/2}\int |H_0|^5
\lesssim_\eps R^{3/2+\eps}M^{5/2} C^{5/8}
$$
since $5=(3/8)(10/3)+(5/8)6$.
Finally, for $R^\omega\le W<\sqrt R$ use
$\|U\|_6\|H\|_6^5$ and \eqref{usizes}. Dividing by $M^3$ gives
$$
\begin{aligned}
C\lesssim_\eps R^\eps\left(
R^{2s-2+\omega}+R^{3/2-s/2} C^{5/8}
+R^{4/3-\omega/2-s/2}C^{5/6}\right).
\end{aligned}
$$
For $\omega=1/2$ the last range of blocks is empty, so its term is omitted.
By considering the largest term on the right, the corresponding
three exponents for $C$, up to $\eps$, are
\begin{equation}\label{three}
2s-2+\omega,\quad 4-4s/3,\quad 8-3\omega-3s .
\end{equation}
For $30/19\le s\le8/5$, take $\omega=1/2$ and use just the first
two. They are at most $17/10$ and $36/19$, respectively.
For $8/5\le s\le9/5$, take $\omega=5(2-s)/4$. The first and
third expressions coincide at $1/2+3s/4\le37/20$.
The middle one decreases from $28/15$ on this interval. This proves \eqref{moderate}.

\subsection{Complex coefficients}
First suppose $a$ is supported on $X$, with $\|a\|_2=1$
and $|a_k|\le2/\sqrt M$. For $j=2,3$ the expansion of the
even moment gives $\int|F|^{2j}\le 2^{2j}\int|H_0|^{2j}$.
If $s\le9/5$, interpolate decoupling for $F$ with
\eqref{moderate}, using
$$
p_*=\frac{3}{22}\frac{10}{3}+\frac{19}{22}\,6,\quad
\frac{19}{22}\frac{36}{19}=\frac{18}{11}=p_*-4 .
$$
If $s\ge9/5$, Proposition~\ref{fullfour} yields
$$
\int |F|^4\lesssim M^{-2} E_2(S)
\lesssim_\eps R^{2/5+\eps}.
$$
On $|F|\le R^{3/4+\eta}$ multiply this bound by
$R^{(3/4+\eta)(p_*-4)}$. The available saving is
$(p_*-4)/4-2/5=1/110$. Thus any fixed $0<\eta<1/180$ suffices. On the complement use
\eqref{highmass}. In either case
$\int|F|^{p_*}\lesssim_\eps R^{p_*-4+\eps}$.

For general normalized coefficients discard those of size less
than $R^{-10}$ at a cost $O(R^{-7})$ in the supremum norm by
\eqref{shellsize}. Group the rest in $O(\log R)$ dyadic ranges
of modulus. If a nonempty group has size $M$ and minimum modulus $a_0$, its
$\ell^2$ norm is at least $\sqrt M a_0$ and its largest modulus at most
$2a_0$. Thus it satisfies the preceding hypotheses after normalization.
The triangle inequality and Cauchy--Schwarz cost
$O(\sqrt{\log R})$ in norm. Reducing $\eps$ proves
\eqref{belowpower}. The remaining assertion of Theorem~\ref{below}
follows from Theorem~\ref{upgrade}.

\section{Spectral projections}\label{shell}
\subsection{Unions of spherical levels in higher dimensions}
Write $r_D(n)=\#\{k\in\Z^D:|k|^2=n\}$, let $E_n=E_{I,n}$ and let $P_{\mathcal I}$ denote orthogonal
projection onto the union of the frequency spheres of squared lengths
in $\mathcal I$. In particular $P_{R,\delta}$ denotes projection
onto $\{k:\left||k|-R\right|\le\delta\}$.

\begin{corollary}\label{unions}
For $D\ge5$, $p>2(D-1)/(D-3)$, $R\ge2$ and every nonempty set
$\mathcal I$ of integers in $[R^2/4,4R^2]$,
$$
\|P_{\mathcal I}\|_{2\to p}\sim_{D,p}
R^{\alpha-D/p}\sqrt{\#\mathcal I}
\sim_{D,p}R^{-D/p}\left(\sum_{n\in\mathcal I}r_D(n)\right)^{1/2}.
$$
In particular $\|P_{R,\delta}\|_{2\to p}
\sim_{D,p} R^{\alpha-D/p}\sqrt{R\delta}$ for $R^{-1}\le\delta\le1$.
\end{corollary}
\begin{proof}
Sum Theorem~\ref{main} by Cauchy--Schwarz and use Parseval.
We have $r_D(n)\lesssim_D n^\alpha$ by the same theorem at infinity.
For the reverse count fix the first $D-4$ coordinates with squared
length at most $n/2$ and with parity making the remaining level odd.
There are $\gtrsim_D n^{(D-4)/2}$ choices for sufficiently large $n$.
Jacobi's four-square formula \cite{Jac} gives at least $4n$ completions.
Small $n$ follow by the four-square theorem. The normalized sum
with equal coefficients on all the levels has real part at least
a constant times the square root of the number of frequencies on
the ball of radius $c/R$ about zero for sufficiently small $c$.
This gives the lower bound. The squared window contains a number
of integers comparable to $R\delta$ in the asserted range.
\end{proof}

\subsection{Four squares and dilation}
In this subsection and the next, $D=4$ and $Q(k)=|k|^2$.

For a positive integer $n$ write
$$
S_n=\{k\in\Z^4: |k|^2=n\},\quad r_4(n)=|S_n|,\quad
E_n a(x)=\sum_{k\in S_n}a_k e(k\cdot x).
$$
Let $j(n)$ be the least
nonnegative integer $j$ for which $n_0=n/4^j$ is an integer
not divisible by eight, and write $R_0=\sqrt{n_0}$.

\begin{theorem}\label{shellconstant}
For $62/11<p\le\infty$ and every $n\ge1$,
\begin{equation}\label{shellexact}
\|E_n\|_{\ell^2\to L^p(\T^4)}\sim_p
R_0^{-4/p}\sqrt{r_4(n)}\sim_p R_0^{1-4/p}\sqrt{\sigma_{-1}(n_0)} .
\end{equation}
For $R\ge2$ and $0<\delta\le1$,
\begin{equation}\label{shellbands}
\|P_{R,\delta}\|_{2\to p}
\lesssim_p R^{1-4/p}\sqrt{R\delta+\log\log(10R)} .
\end{equation}
There are arbitrarily large centers $R$ at which the reverse
inequality holds simultaneously for all $0<\delta\le1$.

More generally, let $\mathcal I$ be any nonempty set of integers in
$[R^2/4,4R^2]$, and let $P_{\mathcal I}$ denote the orthogonal projection onto
the union of the $S_n$ for $n\in\mathcal I$. Set
$V_j=\sum_{n\in\mathcal I:\,j(n)=j}r_4(n)$. For $62/11<p<\infty$,
\begin{equation}\label{shellany}
\|P_{\mathcal I}\|_{2\to p}\sim_p\max_{j\ge0}(R/2^j)^{-4/p}\sqrt{V_j}.
\end{equation}
For $p=\infty$ the exact norm is $(\sum_jV_j)^{1/2}$.
\end{theorem}

\begin{proof}
If $8\mid n$, the four squares modulo eight force all four
coordinates to be even. Thus $S_n=2S_{n/4}$. Dilation by two
preserves probability Haar measure, so we may assume $8\nmid n$
when proving \eqref{shellexact}. In this case Jacobi's identity gives
$$
r_4(n)=8\sum_{\substack{d\mid n\\4\nmid d}}d
\sim n\,\sigma_{-1}(n).
$$
Indeed the exponent of two in $n$ is at most two.
The normalized sum with equal coefficients has modulus
$\gtrsim\sqrt{r_4(n)}$ on the ball of radius $c/\sqrt n$ around
zero, for a small absolute $c$. This proves the lower bound.
At $p=\infty$ Cauchy--Schwarz gives equality in the first
comparison in \eqref{shellexact}.

For $62/11<p<\infty$ the upper bound follows from
Theorem~\ref{below} on the reduced level and the comparison
$r_4(n_0)\sim n_0\sigma_{-1}(n_0)$ just established.

To prove \eqref{shellany}, write $R_j=R/2^j$ and
$K_*=\max_j R_j^{-4/p}\sqrt{V_j}$. Fixing $j$, divide every
frequency in the group by $2^j$ using invariance under dilation.
The new radii are all comparable to $R_j$. On a ball of radius
$c/R_j$ the real part of the normalized equal-coefficient sum
is at least a constant times $\sqrt{V_j}$, proving the lower bound.
For the upper bound let $F_j$ be an arbitrary sum on the $j$th
group with coefficient norm $a_j$. By \eqref{shellexact}
and Cauchy--Schwarz, for $62/11<q\le\infty$,
$$
\|F_j\|_q\lesssim_q a_j R_j^{-4/q}\sqrt{V_j}
\le a_j K_* R_j^{4/p-4/q}
$$
up to a constant. Choose $1/q_\pm=1/p\mp\gamma$ with
$\gamma>0$ small enough that $62/11<q_-<p<q_+<\infty$.
Then
$$
\left\|\sum_jF_j\right\|_p^2
\le 2\sum_{j\ge k}\|F_j\|_{q_+}\|F_k\|_{q_-}
\lesssim_p K_*^2\sum_{j\ge k}2^{-4\gamma(j-k)}a_ja_k
\lesssim_p K_*^2\sum_j a_j^2 .
$$
The case $p=\infty$ in the theorem follows at once by Cauchy--Schwarz
and evaluation at zero.

For \eqref{shellbands} let $\mathcal I$ be the consecutive integers in the
squared window, of cardinality $H\lesssim 1+R\delta$. We may
assume $H\ge1$. Summing \eqref{shellexact} by Cauchy--Schwarz
and using $\sigma_{-1}(n_0)\le\sigma_{-1}(n)$ gives
$$
\|P_{R,\delta}\|_{2\to p}
\lesssim_p R^{1-4/p}\left(\sum_{n\in\mathcal I}\sigma_{-1}(n)\right)^{1/2}.
$$
Let $y=\max(2,H)$ and factor $n=n_s n_b$ according as the primes
are at most $y$ or larger. Write $P_y=\prod_{l\le y}(1-1/l)^{-1}$
over primes $l$. By Mertens' product estimate,
$$
\sum_{n\in\mathcal I}\sigma_{-1}(n_s)
\le H\zeta(2)+P_y\lesssim H .
$$
Indeed a divisor $d$ occurs at most $H/d+1$ times, and the
reciprocals of integers supported on primes at most $y$ sum to $P_y$.
The parts $n_b$ are pairwise coprime since the integers are consecutive.
Hence, with $M=2H!\prod_{n\in\mathcal I} n$,
$$
\begin{aligned}
\sum_{n\in\mathcal I}\sigma_{-1}(n_s)(\sigma_{-1}(n_b)-1)
&\le P_y\left(\prod_{n\in\mathcal I}\sigma_{-1}(n_b)-1\right)\\
&\le \prod_{l\mid M,\ l\ \mathrm{prime}}(1-1/l)^{-1}
\lesssim\log(2H)+\log\log(10R).
\end{aligned}
$$
The last bound follows by using Mertens' estimate up to $\log(10M)$.
There are $O(\log(10M))$ larger prime divisors, and their product
of factors is bounded. This proves \eqref{shellbands}.

For $R\delta\ge1$ there are $\gtrsim R\delta$ levels in $\mathcal I$
not divisible by eight. Jacobi's formula and the small ball
argument give a lower bound $c_p R^{1-4/p}\sqrt{R\delta}$.
Finally choose $R^2$ to be the product of the odd primes up to $y$
as $y$ tends to infinity. By Mertens' estimate,
$\sigma_{-1}(R^2)\sim\log y\gtrsim\log\log(10R)$.
The central sphere alone supplies the remaining term of the lower
bound for every positive width. \end{proof}

\subsection{Why the maximum over scales is needed}\label{examples}
Two examples distinguish \eqref{shellany} from simpler expressions.
Both use consecutive levels. Fix $62/11<p<\infty$.

First, the total count estimate of Corollary~\ref{unions} can fail
even for $\delta=1/R$ in dimension four. Let $y\to\infty$, choose
$4^j\sim\sqrt{\log y}$ and set
$$
n=4^{j+1}\prod_{3\le l\le y,\ l\ \mathrm{prime}}l,\quad
R=\sqrt n .
$$
The squared window contains $n-1,n,n+1,n+2$.
The central level has $j(n)=j$ and $r_4(n)\sim R^2\sqrt{\log y}$.
Every odd prime divisor of any other level exceeds $y$, and
$\log(2n)\lesssim y\log y$. Thus each other level has $O(y)$
distinct odd prime factors and their reciprocals have bounded sum.
By Jacobi's formula each of these levels contributes $O(R^2)$
points. The norm on the central sphere alone exceeds
$R^{-4/p}$ times the square root of the total count by a factor
$\gtrsim_p 2^{4j/p}$.

Second, replacing the maximum in \eqref{shellany} by the square
root of the sum of the squares can overestimate the norm by an
arbitrarily large factor. Let $J$ tend to infinity, and set
$$
B=4^{J+1},\quad b=2-8/p,\quad t_j=2\cdot4^j
\quad (0\le j\le J).
$$
Starting with the first prime above $2B$, take consecutive disjoint
blocks of primes, stopping the $j$th block when the product of
$1+1/l$ over its primes $l$ first reaches $B^2 2^{bj}$.
This is possible by Mertens' theorem and the overshoot factor
is at most two. Write $Y$ for the last prime. By the Chinese
remainder theorem choose $M<n\le2M$ where
$M=B\prod_{3\le l\le Y,\ l\ \mathrm{prime}}l$, imposing
$$
n\equiv0\bmod B,\quad n\equiv0\bmod l\quad(3\le l\le 2B),\quad
n\equiv-t_j\bmod l\quad(l\text{ in block }j),
$$
where $l$ runs over primes. The window with $R=\sqrt n$ and
$\delta=B/(2R)$ has squared levels $n-B+1,\ldots,n+B$.

Primes above $Y$ contribute a bounded factor to each reciprocal
divisor sum as before. Each prime in a block divides just its
assigned level. Since $n+t_j$ has valuation $2j+1$ at two and no
odd prime factor at most $2B$, we get $j(n+t_j)=j$ and
$$
r_4(n+t_j)\sim R^2 B^2 2^{-8j/p}.
$$
Here the product of $(1-1/l)^{-1}/(1+1/l)$ over any block
is at most $\zeta(2)$. For all other levels $k$, Jacobi's formula
gives $2^{8j(k)/p}r_4(k)\lesssim R^2\log(2B)$ since $8/p<2$.
Their total weighted count is $O(R^2 B\log(2B))$.
The maximum in \eqref{shellany} is therefore comparable to
$R^{1-4/p}B$, whereas the square sum gives an extra factor
comparable to $\sqrt{J+1}$.

\subsection{The reduced level for a quaternary form}\label{densities}
From now on let $D=4$ and return to a general fixed $A$.
Write $r_Q(n)=\#S_{Q,n}$. Let $\mathcal B$ be the finite set of
primes dividing $2\det A$, and let $\mathcal P$ consist of the
primes at which $Q$ is anisotropic over $\mathbb Q_l$, that is,
$Q(x)=0$ has only the zero solution there. Then $\mathcal P\subset
\mathcal B$. Indeed, modulo any other prime the first three variables
after diagonalization already give a nontrivial zero by intersecting
two translates of scaled sets of squares, each of cardinality
$(l+1)/2$. This zero is nonsingular and lifts by Hensel's lemma.

For $l\in\mathcal P$ and $n$ represented over $\Z_l$, let $e_l(n)$
be the smallest possible value of $\min_j v_l(x_j)$ among the
solutions $Q(x)=n$ in $\Z_l^4$. Define, on locally represented levels,
$$
b(n)=\prod_{l\in\mathcal P} l^{e_l(n)},\quad
n_*=n/b(n)^2,\quad R_*=\sqrt{n_*}.
$$
For integer points we have $S_{Q,n}=b(n)S_{Q,n_*}$.
There is a primitive local solution at each $l\in\mathcal P$ on
the reduced level. For a fixed $l\in\mathcal P$ the function $v_l(Q(x))$
on primitive vectors in $\Z_l^4$ has a finite upper bound $C_l$
by compactness. In particular
\begin{equation}\label{localorder}
2e_l(n)\le v_l(n)\le2e_l(n)+C_l.
\end{equation}
The definition uses local solutions only. On a nonempty level
one could use the greatest common divisor of the coordinates over
all global solutions at these primes instead. The resulting factor
differs by a bounded multiple by \eqref{localorder}.

For $l\notin\mathcal B$ let $\chi(l)$ be the Legendre symbol of
$\det A$ modulo $l$. Define
$$
P_Q(n)=\prod_{\substack{l\mid n\\l\notin\mathcal B}}
(1+\chi(l)/l),
$$
with $l$ running over primes. We have $P_Q(n_*)=P_Q(n)$ and
$P_Q(n)^{\pm1}\lesssim_\eps R^\eps$ by the divisor bound.

\begin{theorem}\label{exactQ}
Assume \eqref{powerinput} at a finite $p_1\ge4$, as holds unconditionally
for $p_1=62/11$ by Theorem~\ref{below}. For $p_1<p\le\infty$
and every nonempty level,
\begin{equation}\label{exactone}
\|E_{Q,n}\|_{2\to p}
\sim_{Q,p,p_1} R_*^{-4/p}\sqrt{r_Q(n)}
\sim_{Q,p,p_1} R_*^{1-4/p}\sqrt{P_Q(n)} .
\end{equation}
For a finite nonempty set $\mathcal I$ of represented integers in
$[R^2/4,4R^2]$, let $P^Q_{\mathcal I}$ be the corresponding orthogonal
projection. For finite $p>p_1$,
\begin{equation}\label{exactmany}
\|P^Q_{\mathcal I}\|_{2\to p}
\sim_{Q,p,p_1}\max_{b}
(R/b)^{-4/p}\left(\sum_{\substack{n\in\mathcal I\\b(n)=b}}
r_Q(n)\right)^{1/2}.
\end{equation}
Empty levels may be omitted. At infinity the norm is the square
root of the total count.
\end{theorem}

\subsection{A factorization at a fixed spatial fraction}
Keep the notation of Section~\ref{remove}. For $j\in\Z^4$ write
\begin{equation}\label{fixedC}
C_{d,v}(j)=(dv)^{-4}\sum_{a\bmod dv}^*
e_{dv}(-an) S_{dv}(a,vj),\quad c(v)=C_{1,v}(0).
\end{equation}
Factor $v=rs$ with $r\mid d^\infty$, meaning that each prime of $r$
divides $d$, and $(s,d)=1$. Then
\begin{equation}\label{CRT}
C_{d,v}(j)=C_{d,r}(j)c(s).
\end{equation}
In fact, in the expanded sum the phase is
$a(Q(z)-n)/(dv)+z\cdot j/d$. The Chinese remainder theorem
makes the two unit numerators at $dr$ and $s$ independent, and
$z\cdot j/d$ depends only on $z\bmod dr$. This proves \eqref{CRT}.
It also shows that $c$ is multiplicative by the same argument
with any coprime moduli and zero shift.

At a prime $l\notin\mathcal B$, diagonalization and four quadratic
Gauss sums give
$$
c(l^a)=\chi(l)^a l^{-2a} c_{l^a}(n)
$$
with the Ramanujan sum on the right. Indeed, the one-dimensional
sum at a unit coefficient satisfies the usual two-step recursion
at odd prime powers, reducing the exponent by two and contributing
a factor $l$. At exponent one the fourth power of the Gauss
constant is $l^2$, and the product of the four quadratic characters
is $\chi(l)$. At primes in $\mathcal B$ the bound
$|c(l^a)|\lesssim_Q l^{-a}$ follows from \eqref{gauss}.
For any fixed $0<\nu<1$ we obtain
\begin{equation}\label{convergence}
\sum_{s\ge1}s^\nu |c(s)|\lesssim_{\eps,\nu} R^\eps,\quad
\sum_{r\mid d^\infty}r^{\nu-1}\lesssim_{\eps,\nu}d^\eps .
\end{equation}
For the first bound, a prime outside $\mathcal B$ not dividing $n$
contributes a factor $1+l^{\nu-2}$. For $l\mid n$ the factor is
$1+O_\nu(l^{\nu-1})$, and the product of these is $O_{\eps,\nu}(n^\eps)$.
One can replace $\eps$ by $\eps/2$. The second assertion follows
by the same geometric series estimate at the primes of $d$.

Define the local density
$$
\beta_l(n)=\lim_{a\to\infty} l^{-3a}
\#\{k\bmod l^a:Q(k)=n\bmod l^a\}=\sum_{a\ge0} c(l^a).
$$
The equality follows by expanding the congruence in additive
characters and grouping by reduced denominators. Thus for
$l\notin\mathcal B$,
\begin{equation}\label{localden}
\beta_l(n)=(1-\chi(l)l^{-2})
\sum_{a=0}^{v_l(n)}\chi(l)^a l^{-a}.
\end{equation}
Indeed for $t=v_l(n)$ the Ramanujan sum equals $\varphi(l^a)$ when
$1\le a\le t$, equals $-l^t$ when $a=t+1$, and vanishes for $a>t+1$. For $l\mid n$
the right side is $(1+\chi(l)/l)(1+O(l^{-2}))$ and is positive.
For every $d$ it follows that
\begin{equation}\label{outside}
0\le\prod_{l\nmid d}\beta_l(n)
=\sum_{(s,d)=1} c(s) \lesssim_\eps d^\eps P_Q(n).
\end{equation}
Omitting primes dividing $d$ costs at most a product of factors
$1+O(1/l)$ outside $\mathcal B$. The finitely many bad primes
need only an upper bound here.

\subsection{Completion and the improved operator bound}
Fix $4<p<\infty$, an integer $m>p/(p-4)$ and
$0<\eta<\min(1/4,1/(4m))$. Set $H=R^\eta$. Retain
$q\le H$ and $1+R^2|\tau|\le H$ in the kernel formula.
These ranges are in the cores for large $R$. By \eqref{arcbound}
the supremum norm of the remaining terms is
$O_{Q,p}(R^{2-\eta/3})$, taking $\eta,m$ fixed in terms of $p$.
The archimedean integral
$$
\Phi(y)=\int_{1+R^2|\tau|\le H}e(-n\tau)I_\tau(y)\dd\tau
$$
is common to every retained fraction. We have
$|\Phi(y)|\lesssim_B R^2(1+R|y|/H)^{-B}$ by \eqref{decay}.
For each $d\le H$ the coefficient of $\Phi(x-j/d)$ for
$j/d$ reduced is $\sum_{v\le H/d} C_{d,v}(j)$.
By \eqref{gauss}, \eqref{CRT} and \eqref{convergence} at $\nu=1/2$,
$$
\sum_{v>H/d}|C_{d,v}(j)|
\lesssim_\eps R^\eps d^{-1+\eps}(d/H)^{1/2}.
$$
All the fractions, with their translates, are separated by
$H^{-2}$ and $H^3<R$. Consequently we can complete the coefficient
at each fraction with total error $O_{Q,p}(R^{2-\eta/3})$ in
supremum norm. More precisely, the maximum coefficient error is
$O_\eps(R^\eps H^{-1/2})$ and the spatial translates of the decay weight
sum to $O(1)$ since $H/R\le H^{-2}$. We take $\eps<\eta/6$.
The common integral is extracted before completing the coefficients. We have proved
\begin{align}
K(x)&=\sum_{d\le H}\sum_{j\in\Z^4}^*
A_d(j)\Phi(x-j/d)+O_{Q,p}(R^{2-\eta/3}),\label{completed}\\
A_d(j)&=\left(\prod_{l\nmid d}\beta_l(n)\right)
\sum_{r\mid d^\infty}C_{d,r}(j).\label{completedatom}
\end{align}

Regroup the main term of \eqref{completed} by $d\sim J$,
$g=(d,r)\sim G$ and $1+R^2|\tau|\sim T$. A block $U$ satisfies
\begin{align}
\|U\|_\infty&\lesssim_\eps R^2 P_Q(n) J^\eps/(JGT),\label{improvedinf}\\
|\widehat U(k)|&\lesssim_\eps
P_Q(n)\one_{|k|\le CR}T R^{-2}(JG)^{1+\eps}D_{4JG}(\Delta).
\label{improvedmult}
\end{align}
For \eqref{improvedinf} use \eqref{outside}, then
$|C_{d,r}(j)|\lesssim 1/(dr)$ and
$\sum_{r\mid d^\infty,\,g\mid r}1/r\lesssim_\eps d^\eps/g$
for $g\mid d$. Sum over divisors $g$ and use separation as above.
The time integral on this block contributes $O(R^2/T)$ with the
same spatial decay.

For \eqref{improvedmult}, the primitive multiplier at fixed $d,r$
is bounded by \eqref{prim} with $v=r$, a finite arithmetic identity
with no upper restriction on $dr$. We have
$$
\sum_{u\mid d^\infty} W_n(u)
\le\sum_{u\mid d^\infty}\tau(u)/u
=\prod_{l\mid d}(1-1/l)^{-2}\lesssim_\eps d^\eps.
$$
Using \eqref{outside} and grouping by $dg$ as in \eqref{blockmult}
proves \eqref{improvedmult}. Since $dg\le H^2$ we have
$(4JG)^m\le R$ for large $R$. Apply \eqref{moment} and interpolate
as in Section~\ref{remove} with $s=2m/(m-1)$. This gives
$$
\|U*\|_{p'\to p}\lesssim_{\eps,p} P_Q(n)R^{2-8/p}
(JGT)^{-1+2s/p+\eps}.
$$
Since $m>p/(p-4)$, we have $2s/p<1$, and the three dyadic sums converge
for small $\eps$. Use the high value argument of Section~\ref{remove}
at height $R^{1-\eta/8}$. The remainder in \eqref{completed} contributes
$O(R^{-\eta/3+\eta/4}I_p^2)$, which can be absorbed. We obtain
\begin{equation}\label{localextension}
\|E_{Q,n}\|_{2\to p}\lesssim_{Q,p,p_1}
R^{1-4/p}\sqrt{P_Q(n)}
\quad (p_1<p<\infty).
\end{equation}
Indeed the contribution of lower values to the $p$th integral is
$O_\eps(R^{p-4-(p-p_1)\eta/8+\eps})$, and the saving absorbs
any fixed power of $P_Q(n)^{-1}$.

\subsection{Counting and local solubility}
For clarity we recover the counting input from \eqref{completed}.
Setting $x=0$ leaves only $j/d=0/1$ up to the stated error, since
all other shifts have length at least $1/H$.
Changing variables $\xi=Rz$, $t=R^2\tau$ in $\Phi(0)$,
we may extend the $t$ integral to the line at cost $O(R^2/H)$
by \eqref{decay}. The coarea formula and Fourier inversion give
\begin{equation}\label{count}
r_Q(n)=R^2\mathfrak J_Q\prod_l\beta_l(n)+O_Q(R^{2-\eta/3}),
\quad
\mathfrak J_Q=\int_{Q(z)=1}\frac{\dd S(z)}{|\nabla Q(z)|}>0 ,
\end{equation}
where we use an arbitrary fixed sufficiently small $\eta$ and
absorb $P_Q(n)$ in the truncation error. The density in the
coarea formula is smooth near one and the transformed integrand
is absolutely integrable by quadratic decay. This counting argument
uses no restriction input.

For any $l\in\mathcal B$, a solution in $\Z_l^4$ with one partial
derivative of valuation at most $a$ gives
$\beta_l(n)\ge l^{-3(2a+1)}$. Indeed one can vary the other three
coordinates modulo all powers while fixing them modulo $l^{2a+1}$
and solve for the last coordinate by Hensel's lemma.
For a primitive vector one may take $a=v_l(\det(2A))$, by the
adjugate identity. At an isotropic prime start with a primitive
zero. This gives the same lower bound for every $n$ divisible by
$l^{2a+1}$. For the other represented levels the minimum valuation
of a solution is at most $a$, so the derivative bound holds with
$2a$ instead.

Consequently, if $n$ is locally represented at every bad prime,
then on reducing we have
\begin{equation}\label{afterreduction}
r_Q(n)=r_Q(n_*)\sim_Q n_*P_Q(n)
\end{equation}
for all sufficiently large $n_*$. Indeed the reduced level has a
primitive local solution at every anisotropic prime and is locally
represented at the other primes. Apply \eqref{count} with
\eqref{localden} and $P_Q(n_*)^{-1}\lesssim_\eps R_*^\eps$.
If $S_{Q,n}$ is nonempty, the finitely many smaller reduced levels
are covered by changing the constant. By dilation, \eqref{localextension}
at $n_*$ gives the upper bound in \eqref{exactone} for finite $p$.
At infinity the exact norm is $\sqrt{r_Q(n)}$ by Cauchy--Schwarz and
evaluation at zero. The lower bound
follows by testing the normalized sum with equal coefficients on
a ball of radius $c_Q/R_*$ at the reduced level.

\subsection{Summing over dilation factors}
Fix $b$. On the levels with $b(n)=b$, the estimate with their
total count follows from \eqref{exactone} by Cauchy--Schwarz.
Dilating the frequencies down by $b$ and using a ball of radius
$c_Q b/R$ proves the matching lower bound. Denote the right side
of \eqref{exactmany} by $K_*$. We explain why the upper bound
on the union costs only a constant times $K_*$.

For a prime $l\in\mathcal P$ and integer $j\ge0$ let $P_j$ select
frequencies whose entries are all divisible by $l^j$.
This is averaging over translations by $l^{-j}\Z^4/\Z^4$, hence a
conditional expectation onto a decreasing family of invariant
$\sigma$-algebras. Set $\Delta_j=P_j-P_{j+1}$. For a trigonometric
polynomial $F$ of mean zero and $2\le p<\infty$ we have
$$
\|F\|_p^2\le(p-1)\sum_{j\ge0}\|\Delta_j F\|_p^2 .
$$
For a direct proof take $u=P_{j+1}F$, $v=\Delta_j F$.
The derivative at zero of $\|u+tv\|_p^2$ vanishes by conditional
expectation. Its second derivative is at most
$2(p-1)\|v\|_p^2$, by differentiating the integral and using
H\"older. Indeed the second derivative of the outer power $2/p$
contributes a nonpositive term, and the second derivative of
$|u+tv|^p$ is at most $p(p-1)|u+tv|^{p-2}|v|^2$.
If the norm vanishes at any $t$, the squared norm on the line
is just a quadratic. Integrate and telescope, noting that $P_j F=0$
for large $j$.

Iterate this inequality over $\mathcal P$. The projections commute,
and each resulting piece is specified by the minimum coordinate
valuation at every one of these primes. By \eqref{localorder}
only a bounded number of $b$ are possible on any piece.
Indeed if the minimum valuation for a frequency in such a piece is $j_l$,
then $e_l(n)\le j_l\le v_l(n)/2\le e_l(n)+C_l/2$.
The estimate for one $b$ applies to arbitrary subsets by extending
the coefficients by zero. Summing over these boundedly many values
and using exact orthogonality of the input pieces proves
\eqref{exactmany} and Theorem~\ref{exactQ}.

\section{Extremal norms on consecutive levels}\label{extremal}
\subsection{The two scales}
Assume \eqref{powerinput} at $p_1\ge4$ and fix $p_1<p<\infty$.
In particular the results apply with $p_1=62/11$ by Theorem~\ref{below}.
Set $\lambda=1-4/p>0$. For integers $N,H$ with $X\le N\le2X$,
$1\le H\le X$, where $X$ is sufficiently large, define
$$
\mathcal I(N,H)=\{N+1,\ldots,N+H\},\quad
\mathcal M(N,H)=X^{-\lambda}\|P^Q_{\mathcal I(N,H)}\|_{2\to p}^2.
$$
We use the maximum $M^+$ and the least strictly positive value $M^-$
of $\mathcal M(N,H)$ over these $N$. Both depend on $X,H$.
The distinction matters even for a single level, since a form
can miss an entire residue class.

For each $l\in\mathcal B$ let $U_l=Q(\Z_l^4)$, including zero.
For $z\in\prod_{l\in\mathcal B}\Z_l$ define
$$
\begin{aligned}
J(z)&=\{1\le i\le H:z_l+i\in U_l\text{ for all }l\in\mathcal B\},\\
Z(z)&=\{i\in J(z):z_l+i=0\text{ for some }l\in\mathcal P\},\\
k(H)&=\min_{J(z)\ne\varnothing}|J(z)\setminus Z(z)|.
\end{aligned}
$$
When $k(H)=0$, set $m(H)=\min_{J(z)=Z(z)\ne\varnothing}|J(z)|$.
Finally write
$$
\theta=\begin{cases}1&\text{if }\det A\text{ is a square},\\
1/2&\text{otherwise},\end{cases}\quad
\theta_-=1-\theta,\quad L=\log\log X .
$$
\begin{theorem}\label{twoends}
Uniformly for the given range of $H$,
\begin{equation}\label{maxformula}
M^+\sim H+L^\theta .
\end{equation}
For $k(H)>0$ we have
\begin{equation}\label{minformula}
M^-\sim H L^{-\theta_-/k(H)}.
\end{equation}
Only finitely many $H$ can have $k(H)=0$. For each such $H$,
\begin{equation}\label{zeroformula}
M^-= X^{-\lambda/m(H)+o(1)}\quad (X\to\infty).
\end{equation}
If $m(H)=1$, the sharper comparison $M^-\sim X^{-\lambda}$ holds.
The constants in the comparisons may depend on $Q,p,p_1$.
\end{theorem}
For a nonsquare determinant and $H\to\infty$, a uniform lower
bound of order $H$ for $\mathcal M$ holds precisely when
$H\gtrsim\log\log\log X$. A uniform upper bound of order $H$
requires and is implied by $H\gtrsim L^\theta$. This follows
from $k(H)\sim H$ for large $H$ and the proof below, which ensures
that all such windows are nonempty. The constants in these threshold
statements may depend on the constants implicit in the conditions
on $H$. For four squares $\mathcal P=\{2\}$, $U_2=\Z_2$,
$k(H)=H-1$ and $m(1)=1$. The assertion about $\mathcal P$ follows
by scaling the congruence modulo eight, and the assertion about
$U_2$ follows from the four-square theorem and compactness.

\subsection{Local admissibility}
The sets $U_l$ are compact and open. Openness at any nonzero value
follows from the nonvanishing gradient at a solution.
At an isotropic prime it holds at zero as well, by a primitive zero.
At an anisotropic prime, $Q$ represents every nonzero element $a$
of $\mathbb Q_l$ over that field. Indeed, the five-variable form
$Q(x)-ay^2$ is isotropic and $y$ must be nonzero.
There are only finitely many unit square classes since units in
$1+l\Z_l$ for $l$ odd, or $1+8\Z_2$ for $l=2$, are squares by
Hensel's lemma. Choosing one representation in each square class
of the field and scaling shows that all elements of sufficiently
high valuation are represented integrally.

For completeness the five-variable assertion follows by
diagonalization. Up to squares the coefficients are units or $l$
times units. Multiplication by $l$ and another scaling if necessary
give at least three unit coefficients. For odd $l$, a nonsingular
zero modulo $l$ suffices as at the beginning of Section~\ref{densities}.
For $l=2$, if a doubled unit occurs, take two unit entries with
variables one, using also a doubled unit if needed to make the
sum zero modulo four. If all entries are units, take a pair
opposite modulo four, or four entries if they are all equal modulo
four. In either case a spare unit with variable zero or two gives
zero modulo eight, keeping an odd variable at a unit entry.
Hensel's lemma finishes the proof.

Thus each $U_l$ is determined by residues modulo a fixed $l^{a_l}$.
With $\rho=\prod_{l\in\mathcal B}|U_l|>0$ using local probability
Haar measure, periodicity gives $|J(z)|=\rho H+O_Q(1)$ uniformly.
Since $|Z(z)|\le\#\mathcal P$, we obtain
$k(H)=\rho H+O_Q(1)$. The minimum is over a nonempty family,
as one may place a represented number at the first position.

An integer $n$ will be called admissible if it is represented at
every prime in $\mathcal B$. For these integers the local definition
of $b(n)$ applies without any global requirement. As $v_l(n)$
varies at an anisotropic prime, \eqref{localorder} gives
\begin{equation}\label{localB}
b(n)^2\sim_Q \prod_{l\in\mathcal P}l^{v_l(n)} .
\end{equation}
Admissibility and a sufficiently large $n/b(n)^2$ imply global
representation by \eqref{afterreduction}. Using
Theorem~\ref{exactQ}, we have
\begin{equation}\label{costformula}
\mathcal M(N,H)\sim \max_b b^{-2\lambda}
\sum_{\substack{n\in\mathcal I(N,H)\\r_Q(n)>0,\ b(n)=b}}P_Q(n)
\end{equation}
with value zero for an empty projection.

\subsection{The upper envelope}
Let $\mathcal S_\pm$ be the primes outside $\mathcal B$ with
$\chi(l)=\pm1$. By quadratic reciprocity the symbol is a Dirichlet
character on the reduced classes modulo $4\det A$, principal
precisely for a square determinant. Thus by Mertens' theorem in
arithmetic progressions \cite[Theorem~1]{Williams},
\begin{equation}\label{mertens}
\sum_{l\le Y,\ l\in\mathcal S_\pm} l^{-1}
=\theta_\pm\log\log Y+O_Q(1),
\quad \theta_+=\theta,\quad Y\ge3 .
\end{equation}
Here and below $l$ in prime sums denotes a prime.
Discard the factors from $\mathcal S_-$ in $P_Q(n)$. For primes at most $H$
the sum over $\mathcal I(N,H)$ of the remaining products is
at most
$$
H\zeta(2)+\prod_{l\le H,\ l\in\mathcal S_+}(1+1/l)\lesssim H .
$$
Indeed each divisor from the expansion occurs at most $H/d+1$
times. For primes larger than $H$, the factors at different
levels use disjoint sets of primes. The sum of the excesses of
these products over one is bounded by their product minus one.
Multiplying by the largest possible small prime factor gives a
bound for the additional contribution by
$$
\prod_{l\le H,\ l\in\mathcal S_+}(1+1/l)
\prod_{\substack{l>H,\ l\in\mathcal S_+\\ l\mid\prod_{n\in\mathcal I(N,H)}n}}
(1+1/l).
$$
Set $Y=H\log(3X)$. The primes above $Y$ dividing at least one of these levels have bounded reciprocal
sum since the product of the levels is at most $(3X)^H$.
Equation~\eqref{mertens} bounds the last display by
$O((\log Y)^\theta)=O(H+L^\theta)$. This proves the upper bound
in \eqref{maxformula} by \eqref{costformula}.

For the contribution $L^\theta$ to the reverse bound take
$Y=c\log X$ with $c>0$ so small that the product of the primes
up to $Y$ is at most $X^{1/4}$, by Chebyshev's estimate.
Prescribe $N+1$ in a fixed admissible class at all bad primes,
keeping their valuations bounded. For $l\le Y$ in $\mathcal S_+$
take $N+1=0\bmod l$, and for those in $\mathcal S_-$ take
$N+1=1\bmod l$. The Chinese remainder theorem gives such $N$
in $[X,2X]$. Larger prime factors of $N+1$ have bounded reciprocal
sum. Thus $N+1$ is represented and contributes $\gtrsim L^\theta$
in \eqref{costformula}. We will obtain the other term for
$H\ge L^\theta$ from the lower envelope.

\subsection{The lower envelope outside finitely many lengths}
Assume $k=k(H)>0$. First we bound $\mathcal M$ from below for
any nonempty projection. Let $0<\zeta<1/(2+2\#\mathcal P)$.
For $H\le X^\zeta$, exclude for each $l\in\mathcal P$ any
position $i_l$ with
$$
v_l(N+i_l)\ge a_l+\lceil\log_l(2H)\rceil .
$$
There is at most one per prime. At each such prime change the
local shift from $N$ to $-i_l$, preserving $J$ and recording
the excluded admissible positions in $Z$. Consequently there
remain $K\ge k$ admissible positions, with $b(n)^2\lesssim_Q
H^{\#\mathcal P}$ there. They are all represented for large $X$.
If $H>X^\zeta$, retain instead just a single fixed residue class
of admissible numbers with bounded valuations at the bad primes.
Then $K\gtrsim_Q H$ is enough, since $\log L=o(H)$ in this range.
This argument in the two ranges also proves that all windows
of sufficiently large length are nonempty, as $J$ cannot then
be empty.

Let $\mathcal J$ be the retained levels. In both cases
$$
K\gtrsim_Q H,\quad
\sum_{n\in\mathcal J}\log b(n)\lesssim_Q H.
$$
For the second inequality sum the counts $H/l^a+1$ up to the
cutoffs above at the finitely many anisotropic primes. Since the
sum of $1/b$ over integers supported on $\mathcal P$ converges,
\eqref{costformula} gives
$$
\mathcal M(N,H)\gtrsim
\sum_{n\in\mathcal J} b(n)^{-1-2\lambda}P_Q(n).
$$
To estimate the geometric mean, keep just the factors from
$\mathcal S_-$ in $P_Q$. Primes up to $H$ cost at most
$O(\sum_{l\le H}(H/l+1)/l)=O(H)$ in the negative logarithm.
Larger primes occur at most once. Taking $Y=H\log(3X)$ as
before and using \eqref{mertens}, we obtain
$$
\sum_{n\in\mathcal J}\log P_Q(n)
\ge-\theta_-\log L-O_Q(H).
$$
We used $\log\log Y\le\log L+O(1+\log H)$.
The arithmetic-geometric mean inequality gives
$\mathcal M(N,H)\gtrsim H L^{-\theta_-/K}$, which suffices because $K\ge k$ for $H\le X^\zeta$, whereas
$L^{-\theta_-/K}\sim1$ for $H>X^\zeta$. For $H\ge L^\theta$ all windows are
nonempty when $X$ is large, and $L^{-\theta_-/K}\sim1$ in this range as well.
This finishes \eqref{maxformula}.

For the upper bound on $M^-$, if $H\ge\log L$ and $X$ is large,
every window is nonempty. The average over $N$ is $O(H)$ by
$P_Q(n)\le\sigma_{-1}(n)$ and
$\sum_{n\le3X}\sigma_{-1}(n)\lesssim X$. This suffices in this range.
Suppose now $H<\log L$. Take a local shift $z$ realizing $k$.
Prescribe
$$
N\equiv z_l\bmod l^{\lfloor c_1\log X/\log l\rfloor}
\quad(l\in\mathcal B)
$$
with $c_1>0$ small enough that the product of these moduli is
at most $X^{1/8}$. This preserves $J$ and gives
$b(N+i)\gtrsim_Q X^{c_1/2}$ at positions in $Z$ by
\eqref{localB}. Their total contribution in \eqref{costformula}
is negligible since $P_Q(n)\lesssim_\eps X^\eps$.
There is at least one represented level for large $X$ by the
same exclusion argument as above, since $J$ is nonempty and $k>0$.

Again let $Y=c\log X$ with $\prod_{l\le Y} l\le X^{1/4}$.
Take $N\equiv0\bmod l$ for all good primes up to $H$ and
all primes in $\mathcal S_+$ up to $Y$. Distribute the remaining
primes $H<l\le Y$ in $\mathcal S_-$ among the $k$ positions in
$J\setminus Z$. The sums of $-\log(1-1/l)$ assigned to different
positions can be kept within an absolute constant of one another
by assigning each factor to a position of smallest current sum.
Impose $N\equiv-i\bmod l$ for the prime assigned to $i$.
All these congruences hold for some $X\le N\le2X$ by the
Chinese remainder theorem. By \eqref{mertens} the product
assigned to each position is bounded above by
$$
C_Q\exp\left(\frac{-\theta_-\log L+O_Q(1+\log\log(3H))}{k}\right)
\lesssim_Q L^{-\theta_-/k},
$$
using $k\gtrsim_Q H$. The factors from $\mathcal S_+$ for $H<l\le Y$
are absent. For each level $n$ the product over its prime divisors
in $\mathcal S_+$ greater than $Y$ stays bounded.
At primes up to $H$ use the sum of the products from $\mathcal S_+$ as in
the proof of \eqref{maxformula}. Equation~\eqref{costformula}
now gives $\mathcal M(N,H)\lesssim H L^{-\theta_-/k}$,
proving \eqref{minformula}.

\subsection{The shortest intervals}
Suppose $k(H)=0$ and set $m=m(H)$. Here $H$ is bounded solely
in terms of $Q$. Pass to a subsequence with $H$ fixed. Suppose along this sequence that
$0<\mathcal M(N,H)\le X^{-\lambda/m-\epsilon}$ for some
fixed $\epsilon>0$. Pass to a simultaneous $l$-adic limit $z$
of the shifts $N$ at all bad primes. By openness and closedness
$J(N)=J(z)$ eventually, using the diagonal embedding for $N$.
This set is nonempty. Any $i\in J(z)\setminus Z(z)$ has bounded
anisotropic valuations, hence eventually contributes
at least $X^{-o(1)}$ by \eqref{afterreduction} and
\eqref{costformula}. Thus $J=Z$ and $d=|J|\ge m$.
For $m=1$ the norm is at least one for any nonzero projection.
For $m\ge2$ consider the fixed polynomial $f(T)=\prod_{i\in J}(T+i)$.
Its roots are distinct. The $S$-part theorem of Bugeaud, Evertse
and Gy\H{o}ry \cite[Theorem~2.1(i)]{BEG} gives
$$
\prod_{i\in J}b(N+i)^2
\le \prod_{l\in\mathcal P} l^{v_l(f(N))}
\le X^{1+o(1)}.
$$
Indeed $\mathcal P$ is nonempty and $0<|f(N)|\lesssim_Q X^d$.
The cited theorem gives $O_{f,\mathcal P,\eps}(|f(N)|^{1/d+\eps})$
for every $\eps>0$. The polynomial is fixed along the subsequence. Some $b(N+i)^2$ is at most
$X^{1/m+o(1)}$. Its reduced level tends to infinity, so it is
represented and contributes at least $X^{-\lambda/m-o(1)}$,
a contradiction.

Conversely, take $z$ with $J=Z$ and $|J|=m$. For each $i\in J$
select a prime $l_i\in\mathcal P$ with $z_{l_i}=-i$.
These primes must be distinct. At the unselected bad primes prescribe
fixed classes preserving $J$ and keeping the valuations at all the
positions of $J$ bounded. This can be done by perturbing the shift
inside its class to avoid finitely many points and then choosing
a smaller neighborhood. For $m\ge2$ prescribe
$$
v_{l_i}(N+i)=\left\lfloor\frac{\log X}{m\log l_i}\right\rfloor-C
$$
by a single class one power higher. A sufficiently large fixed $C$
makes the product of all moduli at most $X/2$. Take $N$ in the
specified interval. This preserves $J$, and the selected prime
at any other position has valuation bounded in terms of $H$.
Hence $b(N+i)^2\sim_Q X^{1/m}$ for all $i\in J$ by \eqref{localB}.
All these levels are represented for large $X$ and all other levels
are locally excluded. By \eqref{costformula} and \eqref{mertens}
we obtain $\mathcal M(N,H)\lesssim X^{-\lambda/m} L^\theta$.

For $m=1$ we can achieve $\mathcal M(N,H)\sim X^{-\lambda}$.
Let $J=\{i\}$ and $l=l_i$. For any integer $a\ge0$ solve
$Q(l^a v_a)\equiv z_q+i\bmod q^{a_q}$ simultaneously at
$q\in\mathcal B\setminus\{l\}$. This is possible by local
admissibility and the Chinese remainder theorem applied to vectors,
since $l$ is a unit at these primes. Take the vectors $v_a$ from
a fixed finite box and write $M=\prod_{q\ne l,\,q\in\mathcal B}q^{a_q}$.
Each polynomial $Q(v_a+Mt e_1)$ in $t$ is eventually increasing
with ratio of consecutive values tending to one. Thus for a fixed
large $T$ and every $Y\ge T$ one can take $t\in\N$ for which its
value lies in $[5Y/4,7Y/4]$, uniformly in $a$.
Choose $a$ so $Y=X/l^{2a}\in[T,l^2T)$. Taking
$N=l^{2a}Q(v_a+Mt e_1)-i$ gives the prescribed range and $J$,
with one represented level. Every point on that level is divisible
by $l^{a-C_Q}$ for some fixed integer $C_Q>0$ by
anisotropy, so the count is bounded.
This proves \eqref{zeroformula} and the order $M^-\sim X^{-\lambda}$ for $m=1$,
completing Theorem~\ref{twoends}.

\subsection{Computing the local parameters}
The minima involve only finite data. Fix the shifts modulo the
$l^{a_l}$ and compute $J$. Draw a bipartite graph between $J$
and $\mathcal P$ with an edge from $i$ to $l$ when
$z_l+i=0\bmod l^{a_l}$. The maximum possible $|Z|$ in these
classes is the largest matching size. Indeed the primes witnessing
membership in $Z$ are distinct, and a matching can be realized by
setting each matched coordinate exactly equal to the negative of
its assigned position. Thus minimizing the number of unmatched
positions over the nonempty patterns gives $k(H)$, and minimizing
the size of a nonempty fully matched pattern gives $m(H)$.

For an example with more than one matched position take
$$
Q(x)=x_1^2+x_2^2+21(x_3^2+x_4^2).
$$
Here $\mathcal P=\mathcal B=\{2,3,7\}$ and $U_l=\Z_l$ for each
of these primes. At three and seven the valuation of a nonzero
sum of two squares is even, so terms from the two pairs cannot
cancel. Every unit is a sum of two squares by reduction and
lifting, and the second pair supplies odd valuations.
At two, a primitive zero would require all four entries odd
by reduction modulo four, but then the value is four modulo eight.
For the four odd classes modulo eight take $(1,0,0,0)$,
$(0,1,1,1)$, $(0,0,1,0)$ and $(1,1,0,1)$, giving
$1,3,5,7$ respectively. The vectors $(1,1,0,0)$ and $(1,0,1,0)$
give $2,6$. At each of these vectors a partial derivative has
valuation one. Hensel's lemma therefore gives every target of
valuation zero or one. Scaling by powers of two and including
zero gives all of $\Z_2$. Thus $k(H)=\max(H-3,0)$, and for $H=2,3$
the minimum has exponent $-\lambda/H$ in \eqref{zeroformula}.
In contrast, for twice the sum of four squares and $H=1$,
some projections vanish, whereas the smallest positive squared
norm after normalization has order $X^{-\lambda}$.

\subsection{Empty projections and local obstructions}
For a fixed $H$ one can distinguish an empty projection from the
exceptional positive minimum without assuming a local-to-global
principle at small levels. Let $\mathcal E_Q$ be the positive
admissible $u$ for which $b(u)=1$ and $r_Q(u)=0$.
This set is finite by \eqref{afterreduction}. For sufficiently
large $X$ the window has zero projection precisely in the following two cases.
\begin{enumerate}
\item $J(N)=\varnothing$.
\item $J(N)=\{i\}$ and $(N+i)/b(N+i)^2\in\mathcal E_Q$.
\end{enumerate}
In fact, if $|J(N)|\ge2$, apply the same $S$-part estimate to
$\prod_{i\in J(N)}(T+i)$, allowing the finitely many choices for
the set of indices. At least one reduced level tends to infinity,
so the projection is nonzero. If $\mathcal P$ is empty this
follows directly without the $S$-part bound. With just one
admissible level the assertion follows by dilation.

\subsection{The fourth moment hypothesis}\label{conditional}
In four variables consider the hypothesis
\begin{equation}\label{fourhyp}
 \|E_{Q,n}a\|_4\lesssim_{\eps,Q}R^\eps\|a\|_2
 \quad(n\ge1,\ \eps>0).
\end{equation}
Under \eqref{fourhyp}, we may take $p_1=4$ in Theorems~\ref{upgrade},
\ref{exactQ} and~\ref{twoends}. Thus the four-variable comparisons extend to every
fixed $4<p<\infty$. The sphere estimates in Theorem~\ref{shellconstant} extend as
well, by taking $4<q_-<p<q_+$ in the proof of \eqref{shellany}. The argument
removing the small power loss still requires $p>p_1$.

Theorems~1.1 and 1.2 of Wang \cite{Wang} give \eqref{fourhyp} under the
rational-point case of the height inequality in OpenAI's Theorem~A with empty
boundary, as stated in \cite[(1.2)]{Wang}. Indeed the centered ellipsoid $Q(k)=n$ lies in the box of
half-side $\max(2,R/\sqrt{\lambda_{\min}(A)})$, where $\lambda_{\min}(A)>0$
is the least eigenvalue of $A$. We use the height inequality only for this conditional implication. The estimate at $p_1=62/11$ follows from Section~\ref{counts}
independently of \eqref{fourhyp}.

\medskip
\Needspace{4\baselineskip}
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}